\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Nonexistence of essential four-dimensional scalar lattice equations consistent around the five-cube},
 pdfsubject={Essential five-cube consistency for autonomous scalar four-cube equations}}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,cd}

\definecolor{boxfill}{RGB}{238,242,248}
\definecolor{boxaccent}{RGB}{224,232,244}
\tikzset{
  nodebox/.style={draw=black!80,line width=.75pt,fill=boxfill},
  accentbox/.style={draw=black,line width=.9pt,fill=boxaccent},
  openbox/.style={draw=black!75,line width=.7pt,densely dashed,fill=white},
  box/.style={rounded corners=2pt,align=center,inner sep=3pt,font=\footnotesize}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\K}{\mathbb K}

\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}

\newcommand{\ECfive}{\mathrm{EC}_5}
\newcommand{\REV}{\operatorname{REV}}
\newcommand{\INV}{\operatorname{INV}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\MA}{\operatorname{MA}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\TP}{\mathrm{TP}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\title{Nonexistence of essential four-dimensional scalar\\
lattice equations consistent around the five-cube}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/c5-nonexistence}.}}
\date{8 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Multidimensional consistency---requiring an equation on the vertices of an
$n$-cube to extend compatibly to all faces of the $(n+1)$-cube---classifies
integrable scalar lattice equations in dimensions two and three, yet no
genuinely four-dimensional scalar example has ever been found; Bobenko
explicitly posed the existence question in dimension four and above
in~\cite[Problem~14]{BobenkoOWR}. Because affine relations and rational
edge-potential lifts satisfy cube consistency literally, we formalize
nontriviality for autonomous scalar polynomial equations on the sixteen
vertices of the four-cube as \emph{essential five-cube consistency} ($\ECfive$),
requiring absolute irreducibility, generic unique solvability at every vertex,
five-cube consistency on an inhabited principal open set, and two essentiality
clauses (\emph{E1-edge} and \emph{E3-core}) excluding edge-potential reductions
and disguised linearizations.

Over any algebraically closed field $\K$ of characteristic zero, we prove
unconditionally that \emph{no} polynomial $P\in\K[X_v:v\in V_4]$ is
essentially five-cube consistent, without assuming cube symmetry, any a priori
degree bound, or a regular constant background. The entire proof is formally
verified in Lean~4 using only the standard foundational axioms.

The proof combines automatic multiaffinity ($d\le 16$), Branch~I exclusion
($\Delta\ne 0$, which combines with the zero-gradient boundary theorem to
exclude regular constant backgrounds), Hamming-layer reduction to the split-layer
regime, a corner-reversal duality folding the entire double-pole-vanishing
stratum at infinity into the finite singular stratum, and an exhaustive
elimination of all ten direction-reversal orbits of the singular weight-$3$
gradient support via
four general algebraic methods: dead-slot propagation and cleared-pencil
factorization, arbitrary-order regularity cascades with hyperplane rational
rigidity, indeterminacy bootstraps with coordinate-field intersections, and
multiaffine layer-degree exhaustion. The open frontier now shifts strictly
beyond autonomous scalar four-cube equations in characteristic zero.

\medskip
\noindent\textbf{MSC 2020:} 39A36 (Primary); 37K10, 37K60, 14Q99, 68V20 (Secondary).\\
\noindent\textbf{Keywords:} multidimensional consistency, five-cube consistency, Bobenko's Problem~14, multiaffine lattice equations, discrete integrable systems, Lean~4 formalization.
\end{abstract}

% =====================================================================
\section{Introduction}\label{sec:intro}
% =====================================================================

\subsection{Bobenko's four-dimensional question}

A local equation becomes a multidimensional discrete integrable system when
compatible copies can be placed on all intersecting cells of a lattice. For
scalar quad equations on the four vertices of a square, consistency around the
three-cube produced the Adler--Bobenko--Suris classifications~\cite{ABS2003,ABS2009},
subsequently extended to asymmetric quad systems without imposed square symmetry
by Boll~\cite{Boll2011,Boll2012}, and established a systematic link with discrete
differential geometry and lattice integrability~\cite{BSBook,HJNBook}. In
dimension three, Adler, Bobenko, and Suris classified integrable equations of
octahedron type via four-dimensional consistency~\cite{ABS2012}; for scalar
equations relating all eight vertices of a three-cube, Tsarev and Wolf
classified multiaffine equations under full cube symmetry~\cite{TW}, and a
companion paper classifies autonomous multiaffine eight-vertex equations without
symmetry assumptions over algebraically closed fields of characteristic zero,
with the Schwarzian BKP equation as the essential nonlinearizable example.

In dimension four the question is far more delicate. At the 2009 Oberwolfach
problem session Bobenko asked: ``Are there (discrete) integrable systems in
dimension four and higher?'' In his formulation an $n$-dimensional discrete
system is an equation on the vertices of an $n$-cube determining the last
vertex from the others, and it is called integrable if it ``can be consistently
set at all $n$-dimensional faces of an $(n+1)$-dimensional cube''; ``no
examples in dimension four and higher are known''~\cite[Problem~14]{BobenkoOWR}.
In the closely related setting of birational cube maps, Petrera and Suris
likewise record that ``no 4D map which would be 5D consistent is presently
known''~\cite[Conclusions]{PetreraSuris}, while the four-simplex equation of
Bazhanov and Stroganov~\cite{BazhanovStroganov1982}---formulated on sixteen
spin variables attached to a four-dimensional hypercube by Maillet and
Nijhoff~\cite{MailletNijhoff1989}---lives naturally on simplicial rather than
cubic scalar stencils.

Taken literally, Bobenko's question has trivial positive answers: the affine
relation $b\sum_v u_v + c = 0$ ($b\ne 0$) is five-cube consistent on all data
(Theorem~\ref{thm:symmetric}), and the multiplicative mixed difference
$\prod_{|v|\,\mathrm{even}} u_v = \prod_{|v|\,\mathrm{odd}} u_v$ is five-cube
consistent on the nonzero chart (Proposition~\ref{prop:mmd}). Many published
four-dimensional lattice equations also fail genuine four-dimensionality: they
either reduce to three-dimensional relations after passing to edge ratios or
differences, omit vertices of the four-cube, factor as products of lower faces,
or hold only modulo lower equations in a $\tau$-function hierarchy, as noted by
Li, Nijhoff, Sun, and Zhang~\cite[footnote~1]{LNSZ}. In the continuum,
Sakovich documents an analogous phenomenon under linear coordinate changes,
termed ``true integrability in fake dimensions''~\cite{Sakovich}. Likewise,
four-dimensional transformation diagrams whose vertices are surfaces and edges
are Darboux transforms, such as those of Takeshita and
Yasumoto~\cite{TakeshitaYasumoto2026}, are geometric permutability diagrams
rather than sixteen-scalar polynomial equations.

To make the question mathematically sharp, we formulate the polynomial
predicate of \emph{essential five-cube consistency} ($\ECfive$,
Definition~\ref{def:bhcc}) for autonomous scalar equations on the sixteen
vertices of the four-cube $V_4=\{0,1\}^4$, giving a precise algebraic
formulation of Bobenko's four-dimensional problem.

\begin{problem}[Four-cube consistency]\label{prob:o1}
Over a field $\K$, determine whether there exists a polynomial
$P\in\K[X_v:v\in V_4]$ satisfying essential five-cube consistency ($\ECfive$,
Definition~\ref{def:bhcc}), and establish its structural obstructions.
\end{problem}

Figure~\ref{fig:ladder} situates Problem~\ref{prob:o1} on the dimension ladder
of scalar cube-consistent equations.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\footnotesize},
  rung/.style={box,text width=4.0cm,minimum height=3.65cm},
  arr/.style={-{Stealth[length=5pt]},line width=.8pt}]
\node[rung,nodebox] (d2) at (0,0) {\textbf{2D: quad equations}\\[2pt]
  $4$ vertex values, consistent\\ on the three-cube\\[2pt]
  Adler--Bobenko--Suris list\\ (H1--H3, A1--A2, Q1--Q4)\\[2pt]
  Schwarzian KdV: one\\ common M\"obius symmetry};
\node[rung,nodebox] (d3) at (4.7,0) {\textbf{3D: cube equations}\\[2pt]
  $8$ vertex values, consistent\\ on the four-cube\\[2pt]
  Complete symmetry-free\\ classification\\[2pt]
  Schwarzian BKP: independent\\ parity M\"obius symmetries};
\node[rung,accentbox] (d4) at (9.4,0) {\textbf{4D: four-cube equations}\\[2pt]
  $16$ vertex values, consistent\\ on the five-cube\\[2pt]
  Essential five-cube\\ consistency ($\ECfive$, Def.~\ref{def:bhcc})\\[2pt]
  \textbf{Unconditional nonexistence}\\ over char-0 alg.-closed $\K$\\ (Theorem~\ref{thm:main-o1})};
\draw[arr] (d2)--(d3);
\draw[arr] (d3)--(d4);
\node[box,nodebox,anchor=north,text width=13.5cm] (pub) at (4.7,-2.65)
  {\textbf{Published four-dimensional candidates} (Section~\ref{sec:published}, all excluded in stated encodings)\\[2pt]
  \begin{tabular}{@{}l@{\quad}l@{}}
  eight-point $M_1'$ (Wang--Zhang--Maruno) & uses $8$ of $16$ vertices; admits edge potential\\
  King--Schief and dual AKP stencils & $14$ points; no injective unit-cube placement\\
  discrete DKP pair (Shinzawa) & $8$ vertices each; sum (Pfaffian pair) inconsistent\\
  Hirota four-simplex map & map, not scalar; scalar completion obstructed
  \end{tabular}};
\draw[arr,densely dashed] (pub.north -| d4.south) -- node[midway,right=3pt,align=left]
  {fail $\ECfive$} (d4.south);
\end{tikzpicture}
\caption{The dimension ladder for autonomous scalar equations on a single cube.
The four-dimensional rung is Problem~\ref{prob:o1}: over any algebraically
closed field of characteristic zero, Theorem~\ref{thm:main-o1} establishes
unconditional nonexistence.}
\label{fig:ladder}
\end{figure}

\subsection{Main result and proof architecture}

While special families can be ruled out directly over arbitrary
characteristic-zero or infinite fields (Section~\ref{sec:families}), an
unconditional exclusion must handle arbitrary multiaffine degree $d\le 16$
without assuming a regular constant solution. Two structural mechanisms
collapse the all-degree classification over algebraically closed fields of
characteristic zero into a single pipeline:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item \textbf{Corner-reversal duality for the double-pole-vanishing stratum:}
  Corner reversal $Q\mapsto\REV(Q)$ (replacing each $u_v$ by $u_{\mathbf{1}-v}$)
  transports the entire double-pole-vanishing stratum at infinity directly into
  the finite singular stratum without any vanishing-order split
  (Theorem~\ref{thm:dpv-duality}).
\item \textbf{Four general algebraic methods:}
  Once non-singular branches are eliminated, the problem lies inside the ten
  direction-reversal orbits of the weight-$3$ gradient support
  $T=\supp_{W_3}(\nabla\tau)$ on the finite singular stratum, which are
  eliminated uniformly across all degrees $d\le 16$ by dead-slot propagation
  and cleared-pencil factorization (Method~E), regularity cascades with
  hyperplane rational rigidity (Method~R), indeterminacy bootstraps with
  coordinate-field intersections (Method~B), and multiaffine layer-degree
  exhaustion (Method~L).
\end{enumerate}

\begin{theorem}[Unconditional nonexistence of essential scalar five-cube consistent equations]
\label{thm:main-o1}
Let $\K$ be an algebraically closed field of characteristic zero. Then no
polynomial $P\in\K[X_v:v\in V_4]$ is essentially five-cube consistent ($\ECfive$).
\end{theorem}

Theorem~\ref{thm:main-o1} and every step of its proof (Sections~\ref{sec:global-reduction}--\ref{sec:sing}),
together with Theorem~\ref{thm:pivot}, Proposition~\ref{prop:mmd},
Theorems~\ref{thm:jacobian}--\ref{thm:defects}, and the explicit family
$a e_2 + b e_1 + c$ of Theorem~\ref{thm:symmetric} (where the preliminary
reduction from $S_{16}$-invariance to $a e_2 + b e_1 + c$ is an informal
argument),
have been formally verified in Lean~4~\cite{deMouraUllrich2021} using only the standard
foundational axioms, with no unproved assumptions and no trusted external
evaluation (see also~\cite{ShenGuoLiuZhi2026} for related work on certified
polynomial reasoning in Lean~4); background Theorem~\ref{thm:lattice} (global
causal lattice extension on $\N^5$) is not used in the proof of
Theorem~\ref{thm:main-o1} and is omitted from the standalone package. The
standalone Lean~4 formalization is
available at \url{https://github.com/kejace/c5-nonexistence}. Below we present
the mathematical architecture and proof mechanisms, referring readers to the
repository for exhaustive machine-checked case verifications.

The exposition follows the logical structure of the proof.
Sections~\ref{sec:setting}--\ref{sec:controls} formalize $\ECfive$, verify
automatic multiaffinity ($d\le 16$) and illustrate what each clause rejects via
explicit boundary examples, and
establish three general structural theorems on causal lattice extension,
Jacobian rank, and formal defect relations.
Section~\ref{sec:global-reduction} carries out the global all-degree reduction
(ruling out $\Delta\ne 0$---which combines with the zero-gradient boundary
theorem to exclude regular constant roots, a result then invoked inside the
Branch~II normalization---together with $F\equiv 0$ and $W_0\ne 0$)
and proves corner-reversal duality (Theorem~\ref{thm:dpv-duality}), reducing
the problem to the ten singular weight-$3$ support orbits depicted in
Figure~\ref{fig:architecture}. Section~\ref{sec:methods} develops the four
general elimination methods, and Section~\ref{sec:sing} applies them to all ten
singular orbits, beginning with the following intermediate reduction.

\begin{proposition}[Reduction to four singular support orbits]
\label{prop:four-cell-reduction}
Over any algebraically closed field $\K$ of characteristic zero, the global
reductions of Section~\ref{sec:global-reduction} together with the elimination
of the six nonempty support orbits $\{0,1,2,3\}$, $\{0,2,3\}$, $\{1,2,3\}$,
$\{0,3\}$, $\{0,2\}$, and $\{0,1\}$ (plus the subcases $G\equiv 0$ and
$W_3=W_2=0$) in Subsection~\ref{sec:sing-direct} reduce
Problem~\ref{prob:o1} to four remaining singular support orbits: $\{1,2\}$,
$\{0\}$, $\{1\}$, and $W_3=0$ with nonzero weight-$2$ gradient.
\end{proposition}

Subsections~\ref{sec:sing12}--\ref{sec:singw3z} eliminate those final four
singular orbits unconditionally, completing the proof of
Theorem~\ref{thm:main-o1}. Section~\ref{sec:named-and-open} records direct
exclusions of named families over general fields and settles published
four-dimensional candidates, and Section~\ref{sec:open} outlines the open
problems beyond autonomous scalar $\ECfive$.

This paper is part of the Integrable System Atlas; companion papers describe
the atlas, its dimension ladders, and its formal repository, classify
autonomous multiaffine eight-vertex cube equations without imposed symmetry,
and treat the Schwarzian BKP continuum limit and the tetrahedron
refactorization equation.

% =====================================================================
\section{Cube equations, five-cube consistency, and essentiality}
\label{sec:setting}
% =====================================================================

Let $V_n=\{0,1\}^n$ and let $\K$ be a field. A scalar $n$-cube equation is a
polynomial relation $Q(u)=0$ among vertex values $u_v\in\K$, $v\in V_n$. A
polynomial $Q\in\K[X_v:v\in V_n]$ is \emph{multiaffine} if
$\deg_{X_v} Q\le 1$ for every $v\in V_n$. On an $(n+1)$-cube, each $n$-face
inherits the ambient ordering of its $n$ coordinate directions, so an autonomous
equation places the same polynomial $Q$ on every $n$-face without assuming
invariance under coordinate permutations. We write the fifteen non-top slots
of the four-cube as
\[
 (b;\ s_0,s_1,s_2,s_3;\ w_{01},w_{02},w_{03},w_{12},w_{13},w_{23};\ l_0,l_1,l_2,l_3),
\]
where $b=u_{0000}$ is the bottom vertex, $s_i$ has weight~$1$ (bit~$i$ equal
to~$1$), $w_{ij}$ has weight~$2$ (bits $i,j$ equal to~$1$), $l_q$ is the
weight-$3$ vertex missing direction $q$, and $t=u_{1111}$ is the top vertex.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
  edge/.style={draw=black!70,line width=.7pt},
  low/.style={circle,fill=black,inner sep=1.6pt},
  high/.style={circle,draw=black,fill=white,line width=.7pt,inner sep=1.4pt}]
% (a) four-cube
\begin{scope}[scale=1.0]
  \foreach \i/\x/\y in {0/0/0,1/2.5/0,2/0/2.0,3/.75/.68,
    4/2.5/2.0,5/3.25/.68,6/.75/2.68,7/3.25/2.68} {
    \coordinate (b\i) at (\x,\y);
    \coordinate (c\i) at ({.9+.5*\x},{.84+.5*\y});
  }
  \foreach \p/\q in {0/1,0/2,0/3,1/4,1/5,2/4,2/6,3/5,3/6,4/7,5/7,6/7} {
    \draw[edge] (b\p)--(b\q);
    \draw[edge,densely dashed] (c\p)--(c\q);
  }
  \foreach \i in {0,...,7} \draw[black!40,dotted,line width=.6pt] (b\i)--(c\i);
  \foreach \i in {0,...,7} { \node[low] at (b\i) {}; \node[high] at (c\i) {}; }
  \node[below left=-1pt] at (b0) {$u_{0000}$};
  \node[above right=-1pt] at (b7) {$u_{1110}$};
  \node[above=2pt,fill=white,inner sep=1.2pt] at (c7) {$u_{1111}$};
  \node[align=center] at (1.65,-.8) {(a) four-cube: $16$ values};
\end{scope}
% (b) five-cube by weight
\begin{scope}[xshift=5.3cm,yshift=-.45cm]
  \def\dx{.35}
  \foreach \w/\n in {0/1,1/5,2/10,3/10,4/5,5/1} {
    \node[anchor=east] at (-.15,.68*\w) {$\w$};
    \foreach \m in {1,...,\n} {
      \pgfmathsetmacro{\xx}{(\m-(\n+1)/2)*\dx+1.75}
      \ifnum\w<4
        \node[low] at (\xx,.68*\w) {};
      \else
        \node[high] at (\xx,.68*\w) {};
      \fi
    }
  }
  \node[anchor=east,font=\footnotesize] at (-.15,4.02) {weight};
  \draw[rounded corners=3pt,black!60,line width=.6pt]
    (-.05,-.24) rectangle (3.55,2.28);
  \node[anchor=west,align=left,font=\footnotesize] at (3.78,1.02)
    {initial data: $26$ values\\ $y_M$ of weight $|M|\le 3$};
  \node[anchor=west,align=left,font=\footnotesize] at (3.78,2.68)
    {five lower four-faces $L_m$\\ solve weight-$4$ values $z_m$};
  \node[anchor=west,align=left,font=\footnotesize] at (3.78,3.52)
    {five upper four-faces $\Psi_c$\\ give five candidates for $u_{11111}$};
  \draw[-{Stealth[length=4pt]},black!70] (1.75,2.94)--(1.75,3.20);
  \draw[-{Stealth[length=4pt]},black!70] (1.75,2.20)--(1.75,2.52);
  \node[align=center] at (1.75,-.8) {(b) five-cube by weight};
\end{scope}
\end{tikzpicture}
\caption{(a) The four-cube carrying an equation of Problem~\ref{prob:o1}
(filled vertices have last coordinate~$0$, open vertices have last
coordinate~$1$). (b) The $32$ vertices of the five-cube grouped by Hamming
weight. The $26$ initial values $y_M$ ($|M|\le 3$) are free; the five lower
four-faces determine the five weight-$4$ values $z_m$, and the five upper
four-faces yield five candidates for the top value $u_{11111}$.}
\label{fig:cube}
\end{figure}

\subsection{Initial data and five-cube consistency}

On the five-cube $V_5$, the initial data are the $26$ vertices $y_M$ indexed by
subsets $M\subset\{0,1,2,3,4\}$ with $|M|\le 3$. Each lower four-face
$L_m$ ($m\in\{0,\dots,4\}$) omits coordinate~$m$ and solves for the weight-$4$
value $z_m$ at $\{0,1,2,3,4\}\setminus\{m\}$. Each upper four-face $\Psi_c$ ($c\in\{0,\dots,4\}$)
receives eleven direct initial coordinates $y_{d_c(v)\cup\{c\}}$ ($|v|\le 2$,
where $d_c:\{0,1,2,3\}\to\{0,1,2,3,4\}\setminus\{c\}$ is order-preserving) and
four lag coordinates $z_{d_c(q)}$ in slots $l_q$ ($q=0,1,2,3$), producing a
candidate value for the top vertex $u_{11111}$.

For a multiaffine polynomial $Q=A\,t+B$ ($A=\partial_t Q$, $B=Q|_{t=0}$), write
$A_m=A(L_m)$ and $B_m=B(L_m)$ for the lower face coefficients, and let
\[
 \hat A_c = \Bigl(\prod_{m\ne c} A_m\Bigr)\,A(\Psi_c),\qquad
 \hat B_c = \Bigl(\prod_{m\ne c} A_m\Bigr)\,B(\Psi_c)
\]
be the cleared upper slope and constant term in the $26$-variable polynomial
ring $\K[y]$, with cleared cross polynomial
$\operatorname{cross}_{ik}(Q)=\hat B_i\hat A_k - \hat B_k\hat A_i$.

\begin{definition}[Five-cube consistency]\label{def:consistent5}
Following Bobenko's consistency-around-the-cube principle~\cite[Problem~14]{BobenkoOWR},
a polynomial $Q\in\K[X_v:v\in V_4]$ satisfies $\operatorname{Consistent5}(Q)$ if
there exists a polynomial $g\in\K[y]$, not identically zero on $\K^{26}$, such
that every initial datum $y\in\K^{26}$ with $g(y)\ne 0$ admits a unique
completion $(z_0,\dots,z_4,u_{11111})\in\K^6$ on the remaining six vertices of
$V_5$ satisfying all ten four-face equations.
\end{definition}

\begin{theorem}[Exact pivot criterion]\label{thm:pivot}
Let $\K$ be an infinite field and $Q$ multiaffine. Then
$\operatorname{Consistent5}(Q)$ holds if and only if all five lower slopes
$A_m$ are nonzero polynomials and there exists a pivot $k\in\{0,\dots,4\}$ with
$\hat A_k\ne 0$ and $\operatorname{cross}_{ik}(Q)=0$ for every $i$.
\end{theorem}

The nonzero-pivot clause is essential: an explicit multiaffine example has all
crosses against pivot~$0$ equal to zero while $\hat A_0\equiv 0$, and fails
$\operatorname{Consistent5}$ over every infinite field. When $Q$ is
irreducible and depends on $t$, every $\hat A_c$ is automatically nonzero and
the polynomial identity $\hat A_c\hat B_d = \hat A_d\hat B_c$ holds globally on
$\K^{26}$ (and hence restricts to any subvariety where the lower slopes do not
identically vanish).

\subsection{Admissibility, transformations, and essential five-cube consistency}
\label{sec:spec}

\begin{definition}[Admissible data and genericity]\label{def:admissible}
To formalize generic unique solvability at every vertex~\cite[Problem~14]{BobenkoOWR},
an \emph{admissibility polynomial} for $Q\in\K[X_v:v\in V_4]$ at a vertex
$v\in V_4$ is a polynomial $g_v\in\K[X_w:w\in V_4\setminus\{v\}]$, nonvanishing
at some point, such that for every assignment $(u_w)_{w\ne v}\in\K^{15}$ with
$g_v(u)\ne 0$, the equation $Q(u)=0$ has a unique solution $u_v\in\K$. An
\emph{admissible family} $A=\{g_v\}_{v\in V_4}$ supplies such a polynomial at
every vertex, with domain $D_A=\bigcap_{v\in V_4}\{g_v\ne 0\}\subset\K^{16}$. A
domain $D\subset\K^{16}$ is \emph{generic in} the solution locus $Z=\{Q=0\}$ if
$Z\cap D\ne\emptyset$ and every principal Zariski-open set $\{h\ne 0\}$
($h\in\K[X_v:v\in V_4]$) meeting $Z$ also meets $Z\cap D$.
\end{definition}

The symmetry group consists of independent fractional-linear transformations
$u_v\mapsto\mu_0(u_v)$ for $|v|$ even and $u_v\mapsto\mu_1(u_v)$ for $|v|$ odd
(matching the symmetry ladder from Schwarzian KdV to Schwarzian
BKP~\cite{KS2001}), applied on the Zariski-open locus where no pole of $\mu_0$
or $\mu_1$ is hit. A \emph{potential reduction along direction $i$} consists of
a parity-wise M\"obius transformation, rational edge functions $\phi_w$ on the
eight edges parallel to~$i$, and an eight-variable relation $R\subset\K^8$ such
that, on a principal open set generic in the transformed solution locus (where
all maps are defined),
\[
 Q(u)=0\quad\Longleftrightarrow\quad
 \bigl(\phi_w(u_{i=0,w},u_{i=1,w})\bigr)_{w\in V_3}\in R.
\]

\begin{definition}[Essential five-cube consistency ($\ECfive$)]\label{def:bhcc}
We introduce two essentiality clauses to exclude lower-dimensional reductions
and disguised linearizations: a polynomial $P\in\K[X_v:v\in V_4]$ satisfies
\emph{E1-edge} if it admits no potential reduction along any direction, and
\emph{E3-core} if no parity-wise M\"obius transformation turns it into a
nonzero affine-linear relation $\sum_{v\in V_4} c_v u_v + c = 0$
(with $(c_v)_{v\in V_4}\ne 0$) on the transported admissible domain (with a pole-free point).
Combining Bobenko's consistency and solvability requirements with these clauses,
we say that $P$ is \emph{essentially five-cube consistent} (written
$\ECfive(P)$) if:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $P$ is absolutely irreducible;
\item there exists an admissible family $A$ whose domain $D_A$ is generic in $\{P=0\}$;
\item $\operatorname{Consistent5}(P)$ holds;
\item E1-edge and E3-core hold with respect to $A$.
\end{enumerate}
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\footnotesize},
  clause/.style={box,draw=black,line width=.8pt,fill=black!8,text width=4.55cm,minimum height=.88cm},
  ctrl/.style={box,draw=black!60,line width=.5pt,text width=7.2cm,align=left,minimum height=.88cm},
  arr/.style={-{Stealth[length=5pt]},line width=.8pt}]
\node[box,draw=black,line width=.8pt] (P) at (0,0) {polynomial $P\in\K[X_v:v\in V_4]$};
\node[clause,below=.50cm of P] (c1) {(i) absolutely irreducible};
\node[clause,below=.52cm of c1] (c2) {(ii) admissible family $A$ with\\ $D_A$ generic in $\{P=0\}$};
\node[clause,below=.52cm of c2] (c3) {(iii) five-cube consistent\\ ($\operatorname{Consistent5}$)};
\node[clause,below=.52cm of c3] (c4) {(iv) E1-edge and E3-core\\ on that domain};
\node[box,draw=black,line width=1.1pt,below=.50cm of c4] (B) {$P$ satisfies $\ECfive$};
\foreach \a/\b in {P/c1,c1/c2,c2/c3,c3/c4,c4/B} \draw[arr] (\a.south)--(\b.north);
\node[ctrl,right=.90cm of c1] (x1) {rejects facet products $F\cdot G$, perfect-matching
  products, opposite-pair survivor $u_{0000}u_{1111}$};
\node[ctrl,right=.90cm of c2] (x2) {rejects omitted-vertex equations ($M_1'$, discrete DKP,
  $14$-point stencils) and forces multiaffinity};
\node[ctrl,right=.90cm of c3] (x3) {rejects symmetric quadrics with $e_2$, parity sums
  with $a\ne 0$, three-parameter span, and Pfaffian pair};
\node[ctrl,right=.90cm of c4] (x4) {rejects mixed difference~\eqref{eq:mmd} (edge ratios),
  locally admissible examples, and every affine equation};
\foreach \c/\x in {c1/x1,c2/x2,c3/x3,c4/x4}
  \draw[black!60,densely dashed,line width=.6pt] (\c.east)--(\x.west);
\end{tikzpicture}
\caption{The four clauses of essential five-cube consistency ($\ECfive$) and the boundary examples or excluded
families rejected by each clause.}
\label{fig:spec}
\end{figure}

Several foundational consequences follow from Definition~\ref{def:bhcc}:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \textbf{Automatic multiaffinity and full support:} Over any
  algebraically closed field $\K$ of characteristic zero, every $\ECfive$
  polynomial satisfies $\deg_{X_v} P = 1$ for all $v\in V_4$; hence \emph{every
  $\ECfive$ polynomial is multiaffine of total degree $d\le 16$}, and
  $P = A\,t+B$ with $A,B$ coprime in $\K[X_v:v\ne t]$. Dropping generic unique
  solvability permits non-multiaffine cube-consistent equations already in lower
  dimensions~\cite{KN2012}.
\item \textbf{E1-edge implies E3-core} automatically on the irreducible
  admissible locus over any algebraically closed field.
\item \textbf{First-order decidability:} Over algebraically closed fields,
  $\ECfive$ is first-order in the language of rings, though direct quantifier
  elimination over $65{,}536$ coefficients is intractable and motivates the
  structural proof below.
\end{itemize}
Because $\ECfive$ is autonomous and scalar, per-direction lattice parameters
and multifield or multivalued variants are separate problems
(Section~\ref{sec:open}).

% =====================================================================
\section{Boundary examples and necessary structure}\label{sec:controls}
% =====================================================================

\subsection{Boundary examples illustrating the excluded degeneracies}

Explicit boundary examples illustrate the degeneracies rejected by the clauses
of Definition~\ref{def:bhcc}:
\begin{proposition}[Consistency does not give essential dimension]\label{prop:mmd}
Over every infinite field, the multiplicative mixed difference
\begin{equation}\label{eq:mmd}
  \prod_{|v|\,\mathrm{even}} u_v = \prod_{|v|\,\mathrm{odd}} u_v
\end{equation}
is five-cube consistent and does not satisfy $\ECfive$: edge ratios
$r_w=u_{i=1,w}/u_{i=0,w}$ yield an eight-variable potential reduction on the
nonzero chart, violating E1-edge.
\end{proposition}

\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \textbf{Facet products and lifted SBKP:} Any product
  $F(u|_{x_4=0})\cdot G(u|_{x_4=1})$ fails both irreducibility and generic
  admissibility; dropping genericity in Definition~\ref{def:admissible} lets
  facet products spuriously pass the remaining clauses.
\item \textbf{Affine and locally admissible examples:} Every affine equation
  fails $\ECfive$; Adler--Bobenko--Suris nondegeneracy~\cite{ABS2009} is
  equivalent to absolute irreducibility plus full support, and an explicit
  locally admissible equation fails E1-edge over every field.
\end{itemize}

\subsection{Necessary structure of a five-cube consistent equation}\label{sec:structure}

Write $Q(u)=A(u')u_{1111}+B(u')$ (so $u_{1111}=-B(u')/A(u')$) and assume
forward consistency over $\operatorname{Frac}(\K[[\varepsilon]])$. Three
structural theorems govern any regular background of a five-cube consistent
equation:

\begin{theorem}[Causal lattice extension]\label{thm:lattice}
If initial data are prescribed on the coordinate three-skeleton of $\N^5$,
$Q$ is forward consistent, and the recursive construction keeps all solving
pivots nonzero, then solving one admissible four-face per lattice point
produces a unique field satisfying $Q=0$ on every admissible four-face of $\N^5$.
\end{theorem}

\begin{theorem}[Tangent space and Jacobian rank]\label{thm:jacobian}
At any regular five-cube background $b\in\K^{32}$ satisfying the five lower
faces and one upper face, every variation of the $26$ initial values extends
uniquely to a tangent vector of all ten face equations. The tangent space has
dimension~$26$, the $10\times 32$ face Jacobian has rank exactly~$6$, and its
rows satisfy exactly~$4$ independent linear relations.
\end{theorem}

\begin{theorem}[Four defect relations at every order]\label{thm:defects}
For any formal five-cube $x\in\K[[\varepsilon]]^{32}$ with regular background
as in Theorem~\ref{thm:jacobian} whose five lower faces and one upper face
vanish below order $N>0$, the four background row relations annihilate the
order-$N$ coefficients of the ten face residuals.
\end{theorem}

\begin{remark}[Exact sequence at a regular five-cube background]
Let $F:\K^{32}\to\K^{10}$ be the map of ten four-face equations with solution
variety $\mathcal{M}=\{F=0\}$, and let $R_b:\K^{10}\to\K^4$ encode the four
independent background row relations of Theorem~\ref{thm:jacobian}. Then
Theorems~\ref{thm:jacobian} and~\ref{thm:defects} assemble into the exact
sequence
\[
  0 \longrightarrow T_b\mathcal{M} \longrightarrow \K^{32}
    \xrightarrow{\;dF_b\;} \K^{10}
    \xrightarrow{\;R_b\;} \K^4 \longrightarrow 0,
\]
in which the four defect relations cut out $\ker R_b = \operatorname{im}(dF_b)$,
annihilating the order-$N$ face residuals at every formal order~$N>0$.
\end{remark}

% =====================================================================
\section{All-degree reduction (\texorpdfstring{$d\le 16$}{d <= 16}) and corner-reversal duality}
\label{sec:global-reduction}
% =====================================================================

From this point through Section~\ref{sec:sing}, let $\K$ be an algebraically
closed field of characteristic zero, and let $P\in\K[X_v:v\in V_4]$ satisfy
$\ECfive$. By Section~\ref{sec:spec}, $P$ is automatically multiaffine of full
support ($d\le 16$), irreducible, five-cube consistent, and E1-essential.

\subsection{All-degree exclusion of regular constant backgrounds}\label{sec:constbg}

A \emph{regular constant root} of $P$ is a scalar $c\in\K$ such that
$P(c,\dots,c)=0$ and $\partial_t P(c,\dots,c)\ne 0$. At any such root, the
first-jet consistency equations force the gradient to be a Segre tensor
$\partial_v P(c,\dots,c) = g_{\mathrm{top}}\prod_{i:\,v_i=0} r_i$ for a
vector $r\in\K^4$.

\begin{theorem}[No regular constant root in any degree]\label{thm:constbg}
No $\ECfive$ polynomial $P$ of any degree $d\le 16$ admits a regular constant
root.
\end{theorem}

In the verified proof, Theorem~\ref{thm:constbg} is derived directly from the
zero-gradient boundary theorem and Branch~I (Theorem~\ref{thm:branch1} below):
at any regular constant root $c\in\K$, the zero-gradient boundary exclusion
forces every partial derivative $\partial_v P(c,\dots,c)$ to be nonzero (in
particular $r\in(\K^\times)^4$ and $\partial_b P(c,\dots,c)\,\partial_t
P(c,\dots,c)\ne 0$), while evaluating the layer
discriminant~\eqref{eq:alldeg-layer} at $(c,c,c)$ yields
$\Delta(c,c,c)=-\partial_b P(c,\dots,c)\,\partial_t P(c,\dots,c)\ne 0$, which
Theorem~\ref{thm:branch1} excludes. Theorem~\ref{thm:constbg} is then invoked
inside the Branch~II normalization in the split-regular World~II case where the
upper weight-$3$ gradient support is empty: the layer solve $\varphi\equiv c_0$
is constant, and translating by~$c_0$ produces a normalized $\ECfive$
polynomial~$Q$ with $\beta=\delta=0$, vanishing upper non-top gradients, and
$A_{\mathrm{lay}}(0,0,0,0)=0$ (forced by Theorem~\ref{thm:constbg} since
$Q(0,\dots,0)=0$). (The repository also retains an independent direct
exhaustion of the $16$ \emph{sign corners} $r\in\{\pm 1\}^4$ and the \emph{open
Segre $4$-torus} $(\K^\times)^4\setminus\{\pm 1\}^4$ as an alternative route
outside the main proof's import closure.)

\subsection{Hamming-layer decomposition and Branch~I (\texorpdfstring{$\Delta\ne 0$}{Delta != 0})}

Restrict $P$ to the five-variable Hamming-layer profile $(Lx)_v = x_{|v|}$.
Because $P$ is multiaffine of arbitrary degree $d\le 16$, its layer polynomial
has exact bilinear endpoint decomposition
\begin{equation}\label{eq:alldeg-layer}
 F(x_0,x_1,x_2,x_3,x_4) := P(Lx)
  = \alpha(x_1,x_2,x_3)\,x_0x_4 + \beta(x_1,x_2,x_3)\,x_0
    + \gamma(x_1,x_2,x_3)\,x_4 + \delta(x_1,x_2,x_3),
\end{equation}
with all-degree endpoint discriminant $\Delta := \alpha\delta - \beta\gamma\in\K[x_1,x_2,x_3]$.
Write $A_{\mathrm{lay}}(x_0,x_1,x_2,x_3)=\alpha x_0+\gamma$ and
$B_{\mathrm{lay}}=\beta x_0+\delta$.

\begin{theorem}[Branch~I exclusion: $\Delta\ne 0$]\label{thm:branch1}
No $\ECfive$ polynomial $P$ of any degree $d\le 16$ satisfies $\Delta\ne 0$.
\end{theorem}

\begin{proof}[Proof architecture]
When $\Delta\ne 0$, the layer recurrence $x_4 = -(\beta x_0+\delta)/(\alpha x_0+\gamma)$
is dominant and produces a consecutive layered pair normalized by a six-level
affine gauge to a projective Segre pair $(P_{\mathrm{lo}},P_{\mathrm{up}})$
with common Segre gradient $r\in(\K^\times)^4$, $r_3=1$, preserving
irreducibility, full support, multiaffinity, and E1-edge. The projective
$3$-torus $(\K^\times)^3\setminus\{\pm 1\}^3$ and all $7$ mixed sign corners
$\{\pm 1\}^3\setminus\{(1,1,1)\}$ are eliminated first, followed by the unique
diagonal corner $r=(1,1,1,1)$.
\end{proof}

\subsection{Branch~II (\texorpdfstring{$\Delta=0$}{Delta = 0}): vanishing layer, split normal form, and World~I}

With $\Delta=0$, the layer polynomial $F$ splits cleanly into two cases:

\paragraph{Subcase II.1: Vanishing layer ($F\equiv 0$).}
Stratifying the vanishing orders of $A_{\mathrm{lay}}$ and $B_{\mathrm{lay}}$
under corner reversal $\REV$ and common inversion $\INV$
(Definition~\ref{def:sing-dpv}) rules out every asymmetric and proportional
order configuration, reducing $F\equiv 0$ to simultaneous vanishing of the
top-layer coefficients of $A$ and $B$; high-order Taylor analysis and
dead-slot propagation (Theorem~\ref{thm:method-e1}) then eliminate every
remaining configuration.

\paragraph{Subcases II.2--II.3: Nonzero split layer ($F\not\equiv 0$) and World~I.}
Using common translation, common inversion $\INV(P)$, and corner reversal
$\REV(P)$ (Definition~\ref{def:sing-dpv}), every nonzero-layer Branch~II
polynomial normalizes to an $\ECfive$ polynomial $Q$ with $\alpha\ne 0$ and
$\Delta=0$. The layer solve is then independent of $x_0$:
\[
 \varphi(x_1,x_2,x_3) := -\frac{\beta(x_1,x_2,x_3)}{\alpha(x_1,x_2,x_3)},
 \qquad
 \text{with } \Delta=\alpha\delta-\beta\gamma=0.
\]
Pole collapse (vanishing of the cleared leading coefficient on the upper layer)
is either eliminated by a parity-wise M\"obius transformation or folded into
the singular shifted-product locus where $A(Y_0)=B(Y_0)=0$ at the upper layered
point
$Y_0=(x_1;x_2\cdot\mathbf{1};x_3\cdot\mathbf{1};\varphi(x_1,x_2,x_3)\cdot\mathbf{1})$.
Every three-dimensional facet collapse (in which the equation reduces trivially
on a three-cube facet) is unconditionally excluded.

Define the weight-$1$ layer Wronskian
$W_0(Q) = \alpha\,\partial_{x_1}\beta - \beta\,\partial_{x_1}\alpha$.
A sharp duality identity proves $W_0(\REV Q)=0 \iff W_0(Q)=0$, partitioning all
nonzero-layer Branch~II candidates into two $\REV$-self-dual regimes:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{World~I ($W_0(Q)\ne 0$):} Unconditionally eliminated in all
  degrees $d\le 16$ via the one-step jet rank cascade
  ($\rank\ge 2 \to \rank 1 \to \rank 0$).
\item \textbf{World~II ($W_0(Q)=W_0(\REV Q)=0$):} Here $\varphi=\varphi(x_2,x_3)$
  is independent of $x_1$. Writing the normalized lower layered gradient of
  $\tau=-B/A$ at a generic layered point $x_0$ as
  $\nu=(\nu_b;\mathbf{c};\mathbf{a};\mathbf{g}):=d\tau(x_0)$ (with weight-$1$
  components $\mathbf{c}=(c_0,c_1,c_2,c_3)$), one obtains $\nu_b=0$ and
  $\sum_{i=0}^3 c_i=0$.
\end{itemize}

\subsection{Degenerate split-layer regime (World~II) and corner-reversal duality}
\label{sec:dpv-bridge}

Within World~II, every non-singular configuration---split-regular facet
configurations (where the case of empty upper weight-$3$ gradient support is
normalized by constant translation via Theorem~\ref{thm:constbg} before
eliminating all remaining layers), regular or reversed poles, pole lines, and
proportional-bottom strata---is eliminated directly or reduced to the finite
singular stratum. Only the two degenerate strata introduced below remain.

\begin{definition}[Corner reversal, finite singular stratum, and double-pole-vanishing stratum]
\label{def:sing-dpv}
We introduce the following involution and degenerate World~II strata for the
all-degree classification:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Corner reversal and common inversion:} For $Q\in\K[X_v:v\in V_4]$,
  the \emph{corner reversal} $\REV(Q)$ is obtained by reversing the four-cube
  diagonal, replacing each variable $X_v$ by $X_{\mathbf{1}-v}$
  ($\mathbf{1}=(1,1,1,1)$). The \emph{common inversion} $\INV(Q)$ is the
  cleared numerator obtained by substituting $X_v\mapsto X_v^{-1}$ at every
  vertex $v\in V_4$.
\item \emph{Finite singular stratum ($\mathrm{Sing}$):} A polynomial
  $Q=A\,t+B$ belongs to $\mathrm{Sing}$ if it satisfies $\ECfive$, lies in
  split-layer normal form ($\alpha\ne 0$, $\Delta=0$) and World~II
  ($W_0(Q)=W_0(\REV Q)=0$), its upper layered point
  $Y_0=(x_1;x_2\mathbf{1};x_3\mathbf{1};\varphi(x_2,x_3)\mathbf{1})$ lies in
  the indeterminacy locus $I=\{A=B=0\}$ with vanishing cleared upper leading
  coefficient, and all $2\times 2$ minors of the bottom and weight-$2$ layered
  gradients of $A$ and $B$ vanish at generic pole triples $(x_1,x_2,x_3)$
  (evaluated at the layered pole $x_0=-\gamma/\alpha$ where
  $A_{\mathrm{lay}}=B_{\mathrm{lay}}=0$).
\item \emph{Double-pole-vanishing stratum ($\mathrm{DPV}$):} A World~II
  polynomial $Q$ belongs to $\mathrm{DPV}$ if both $Q$ and $\REV Q$ lie in the
  split-layer singular shifted-product locus (vanishing cleared upper
  coefficients), both have nonzero $x_3$-layer Wronskian
  $W_2:=\alpha\,\partial_{x_3}\beta-\beta\,\partial_{x_3}\alpha\ne 0$, and
  both have identically vanishing top polynomials $A,B$ on generic layered pole
  triples (with perturbed closure blocked on both sides).
\end{enumerate}
\end{definition}

Corner-reversal duality transports the entire double-pole-vanishing stratum
directly into $\mathrm{Sing}$ in a single step, without any vanishing-order
split or separate double-pole case eliminations.

\begin{theorem}[Corner-reversal duality: $\REV(\mathrm{DPV})\subset\mathrm{Sing}$]
\label{thm:dpv-duality}
If $Q\in\K[X_v:v\in V_4]$ belongs to the double-pole-vanishing stratum
$\mathrm{DPV}$, then its corner reversal $\REV Q$ belongs to the finite
singular stratum $\mathrm{Sing}$. Consequently, the exclusion of
$\mathrm{Sing}$ in Section~\ref{sec:sing} directly excludes the entire
double-pole-vanishing branch without an order hypothesis.
\end{theorem}

\begin{proof}
By corner-reversal equivariance and the involution $\REV(\REV Q)=Q$, the
polynomial $\REV Q$ itself belongs to $\mathrm{DPV}$ and hence satisfies every
defining condition of $\mathrm{Sing}$ except the vanishing of the $2\times 2$
bottom/weight-$2$ layered gradient minors of $(A,B)$ on generic pole triples.
Because $W_2(\REV Q)\ne 0$, the exact layer-sum Wronskian identity forces the
sum of the four weight-$3$ lower gradients of $\REV Q$ to be nonzero, so
$\REV Q$ has nonempty weight-$3$ lower gradient support. Across all fifteen
nonempty weight-$3$ supports (reduced by direction reversal to a nonzero
gradient in slot~$l_0$ or~$l_1$), the double-pole-vanishing hypotheses force
all six $2\times 2$ bottom/weight-$2$ layered gradient minors of $\REV Q$ to
vanish identically on generic layered pole triples, with no bottom-top
vanishing-order hypothesis. Thus $\REV Q\in\mathrm{Sing}$, and applying the
finite singular exclusion of Section~\ref{sec:sing} to $\REV Q$ closes the
entire $\mathrm{DPV}$ branch directly.
\end{proof}

Figure~\ref{fig:architecture} depicts the resulting unified reduction from
$\ECfive$ to the ten singular weight-$3$ support orbits.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\scriptsize},
  nd/.style={box,text width=3.65cm,minimum height=1.50cm},
  nd3/.style={box,text width=3.65cm,minimum height=1.55cm},
  wide/.style={box,text width=5.05cm,minimum height=1.20cm},
  wide5/.style={box,text width=5.05cm,minimum height=1.32cm},
  arr/.style={-{Stealth[length=4.5pt]},line width=.75pt}]
\node[box,accentbox,text width=7.8cm,minimum height=.88cm] (root) at (0,0)
  {$\ECfive(P)$ over an algebraically closed char-$0$ field $\K$\\
   $\implies$ multiaffine, full support ($d\le 16$)};

\node[nd,nodebox] (b1)  at (-4.95,-2.00) {Branch~I ($\Delta\ne 0$)\\ $3$-torus, mixed\\ \& diagonal\\ \emph{Eliminated} (Thm.~\ref{thm:branch1})};
\node[nd,nodebox] (b2)  at ( 0.00,-2.00) {Branch~II\\ ($\Delta=0$, $F\not\equiv 0$)\\ split layer $\alpha\ne 0$};
\node[nd,nodebox] (lvl) at ( 4.95,-2.00) {Branch~II ($F\equiv 0$)\\ order strata\\ \& dead slots\\ \emph{Eliminated}};

\coordinate (rdrop) at ($(root.south)!0.5!(root.south |- b2.north)$);
\foreach \x in {b1,b2,lvl}
  \draw[arr] (root.south) -- (rdrop) -| (\x.north);

\node[nd3,nodebox] (cb) at (-4.95,-4.25) {Regular constant root\\ from zero-grad \& Branch~I\\ \emph{Eliminated} (Thm.~\ref{thm:constbg})};
\node[nd3,nodebox] (w2) at ( 0.00,-4.25) {World~II ($W_0=0$)\\ non-singular excluded\\ (empty-$W_3$ norm.\\ via Thm.~\ref{thm:constbg})};
\node[nd3,nodebox] (w1) at ( 4.95,-4.25) {World~I ($W_0\ne 0$)\\ one-step jet rank cascade\\ \emph{Eliminated}};

\draw[arr] (b1.south) -- node[right=2pt,font=\scriptsize] {zero-grad} (cb.north);
\draw[arr,densely dashed] (cb.east) -- node[above=2pt,font=\scriptsize] {norm.} (w2.west);
\coordinate (b2drop) at ($(b2.south)!0.5!(b2.south |- w2.north)$);
\draw[arr] (b2.south) -- (w2.north);
\draw[arr] (b2.south) -- (b2drop) -| (w1.north);

\node[wide,nodebox] (dpv)  at (-3.65,-6.45) {Double-pole-vanishing ($\mathrm{DPV}$):\\
  entire branch transported directly\\ (no order hypothesis)};
\node[wide,nodebox] (sing) at ( 3.65,-6.45) {Finite singular stratum ($\mathrm{Sing}$):\\
  $10$ $W_3$-support orbits\\ (plus $G\equiv 0$)};

\coordinate (w2drop) at ($(w2.south)!0.5!(w2.south |- sing.north)$);
\draw[arr] (w2.south) -- (w2drop) -| (dpv.north);
\draw[arr] (w2.south) -- (w2drop) -| (sing.north);
\draw[arr,line width=.9pt] (dpv.east) -- node[above=2pt,align=center,font=\scriptsize]
  {$\REV$\\[-1pt](Thm.~\ref{thm:dpv-duality})} (sing.west);

\node[wide5,nodebox] (sK) at (-3.65,-8.55) {Six direct orbits ($|T|\ge 3$, $\{0,3\}$, $\{0,2\}$, $\{0,1\}$),\\
  $G\equiv 0$, $W_3=W_2=0$\\
  \textbf{Eliminated} (Prop.~\ref{prop:four-cell-reduction})};
\node[wide5,accentbox] (sP) at ( 3.65,-8.55) {Final $4$ orbits: $\{1,2\}$, $\{0\}$, $\{1\}$,\\
  and $W_3=0$ (nonzero $W_2$)\\
  \textbf{Eliminated} (Thm.~\ref{thm:main-o1})};

\coordinate (sdrop) at ($(sing.south)!0.5!(sing.south |- sP.north)$);
\draw[arr] (sing.south) -- (sdrop) -| (sK.north);
\draw[arr] (sing.south) -- (sP.north);
\end{tikzpicture}
\caption{Unified all-degree ($d\le 16$) proof architecture for
Problem~\ref{prob:o1}, culminating in Theorem~\ref{thm:main-o1}.}
\label{fig:architecture}
\end{figure}

% =====================================================================
\section{Four general elimination methods}\label{sec:methods}
% =====================================================================

Throughout this section $Q=A\,t+B$ is multiaffine, irreducible, of full
support, and five-cube consistent, with $\tau=-B/A$, indeterminacy locus
$I=\{A=B=0\}\subset\K^{15}$ ($\dim I\le 13$), and face maps $L_m,\Psi_c$. At a
layered datum $y_0$ with lower profile $x_0$, $A(x_0)\ne 0$, and upper image
$Y_0=\Psi_c(y_0)\in I$, the differential $J_c=d\Psi_c(y_0):\K^{26}\to\K^{15}$
depends only on $\nu=(0;\mathbf{c};\mathbf{a};\mathbf{g})=d\tau(x_0)$; face $c$
is \emph{onto} at $y_0$ if $\rank J_c=15$, and $\Dom=\{c:\rank J_c=15\}$.

\subsection{Method E: Dead-slot propagation (E1) and cleared-pencil factorization (E2)}
\label{sec:method-e}

\paragraph{Method E1 (Dead-slot propagation on $S_1$).}
On the eleven-dimensional collapse locus
$S_1=\{s_1=s_2=s_3,\ w_{12}=w_{13}=w_{23}\}\subset\K^{15}$, a slot $v$ is
\emph{dead} on a family if its Wronskian $W_v = (\partial_v A) B - A (\partial_v B)$
vanishes identically there.

\begin{theorem}[Dead-slot propagation on $S_1$]\label{thm:method-e1}
For every irreducible, full-support, multiaffine, five-cube consistent
polynomial $Q$ over an infinite field, if $l_0$ is dead on $S_1$, then all
eight slots $b,s_0,w_{01},w_{02},w_{03},l_1,l_2,l_3$ are dead on $S_1$.
\end{theorem}

Theorem~\ref{thm:method-e1} drives both the vanishing-layer closure
(Section~\ref{sec:global-reduction}) and the singular $\{1\}$ orbit
(Subsection~\ref{sec:sing1}).

\paragraph{Method E2 (Cleared-pencil UFD factorization, unit transfer, and adjacent-swap links).}
In the UFD $\K[y]$, $\hat A_c\hat B_d=\hat A_d\hat B_c$ ($\hat A_0\ne 0$)
yields the global reduced top fraction $\Phi_{\mathrm{top}}=N/D$
($\gcd(N,D)=1$, $D\ne 0$) and common factors $G_c\in\K[y]$ with
\begin{equation}\label{eq:ufd-factor}
 \hat A_c = G_c\,D,\qquad \hat B_c = -G_c\,N\qquad (c=0,\dots,4).
\end{equation}
Let $Z=\{N=D=0\}\subset\K^{26}$ be the global indeterminacy locus.

\begin{theorem}[Unit transfer (Theorem~U) and adjacent-swap links (Theorem~S)]
\label{thm:method-e2}
Let $y_0$ be a regular layered datum with $Y_0=\Psi_c(y_0)\in I$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item \emph{Unit transfer (Theorem~U):} If face $c_0$ is onto at $y_0$, then
  $G_{c_0}(y_0)\ne 0$. Consequently, for every nonzero pencil member
  $F=\alpha A+\beta B$ with lowest homogeneous Taylor form $P_F$ of order
  $r_F\ge 1$ at $Y_0$, every face $d\in\{0,\dots,4\}$ satisfies
  \begin{equation}\label{eq:unit-transfer}
    P_F\circ J_d = e_d\,(P_F\circ J_{c_0}),\qquad
    e_d := \frac{G_d(y_0)}{G_{c_0}(y_0)}\in\K
  \end{equation}
  with the \emph{same} scalar $e_d$ independent of $(\alpha,\beta)$. Face $d$
  is \emph{usable} ($P_F\circ J_d\not\equiv 0$ for all $F$) iff $e_d\ne 0$.
\item \emph{Adjacent-swap dichotomy (Theorem~S):} Let $\Delta_{c,c+1}\subset\K^{26}$
  ($\dim=19$; abbreviated $\Delta_{01}$, $\Delta_{12}$, $\Delta_{23}$,
  $\Delta_{34}$ for the four adjacent pairs) be the fixed locus of swapping
  directions $c$ and $c+1$. On $\Delta_{c,c+1}$, $\Psi_c=\Psi_{c+1}$ and
  $(G_c-G_{c+1})D=(G_c-G_{c+1})N=0$. Since $\K[\Delta_{c,c+1}]$ is a domain,
  either \emph{transfer link} holds ($G_c=G_{c+1}$ on $\Delta_{c,c+1}$, hence
  $e_c=e_{c+1}$, in which case \emph{faces $c$ and $c+1$ are linked}), or
  \emph{swap collapse} occurs ($\Delta_{c,c+1}\subset Z$, i.e., $N=D=0$
  identically on $\Delta_{c,c+1}$, forcing $\Psi_d(\Delta_{c,c+1})\subset I$
  for every $d\in\{0,\dots,4\}$).
\item \emph{First-order link criteria (L1--L3):} Swap collapse
  $\Delta_{c,c+1}\subset Z$ is impossible (so faces $c$ and $c+1$ are linked)
  whenever any of the following holds:
  \textup{(L1)} $\rank(J_c|_{T\Delta_{c,c+1}})\ge 14>\dim I$;
  \textup{(L2)} a helper face $d\notin\{c,c+1\}$ maps $\Delta_{c,c+1}$
  dominantly onto the $11$-dimensional direction-symmetry locus $\Sigma_{jk}$
  (where $A|_{\Sigma_{jk}}\not\equiv 0$ since $A(x_0)\ne 0$, so
  $\dim(\Sigma_{jk}\cap I)\le 10$); or
  \textup{(L3)} the restricted differential $J_d|_{T\Delta_{c,c+1}}$ into
  $T\Sigma_{jk}$ has rank at least~$11$ (violating $\dim(\Sigma_{jk}\cap I)\le 10$).
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tabular}{@{}c@{}}
\begin{tikzcd}[column sep=4.2em, row sep=2.5em]
  \Delta_{c,c+1} \arrow[r, hook, dashed] \arrow[d, "\Psi_d"']
    & U \setminus Z
      \arrow[r, shift left=0.85ex, dashed, "\Psi_c"]
      \arrow[r, shift right=0.85ex, dashed, "\Psi_{c+1}"']
      \arrow[rr, bend left=30, "{\Phi_{\mathrm{top}}=[N:D]}"]
    & \K^{15} \setminus I \arrow[r, "{\tau=[-B:A]}"'] \arrow[d, hook]
    & \mathbb{P}^1 \\
  \Sigma_{jk} \arrow[rr, hook]
    & & \K^{15} &
\end{tikzcd} \\[6pt]
{\footnotesize (a) Geometric cocone, adjacent-swap equalizer $\Delta_{c,c+1}$, and helper map $\Psi_d$ ($d\notin\{c,c+1\}$)} \\[12pt]
\begin{tikzcd}[column sep=5.0em]
  \mathcal{O}_{\K^{15},Y_0} \arrow[r, "\text{completion}", "\text{flat}"']
    & \widehat{\mathcal{O}}_{\K^{15},Y_0}
      \arrow[r, "\Psi_{c_0}^*", "\text{faithfully flat}"']
    & \widehat{\mathcal{O}}_{\K^{26},y_0}
    & \widehat{\mathcal{O}}_{\K^{15},Y_0} \arrow[l, "\Psi_d^*"']
\end{tikzcd} \\[4pt]
{\footnotesize (b) Local-ring flat pullback for Theorem~U (unit transfer at an onto face $c_0$)}
\end{tabular}
\caption{Geometric and local-algebraic structure of Method~E2
(Theorem~\ref{thm:method-e2}). Here $U=\{\prod_m A_m\ne 0\}\subset\K^{26}$ is
the open locus where all five upper faces $\Psi_0,\dots,\Psi_4$ are regular;
dashed arrows in~\textup{(a)} are defined away from $Z$ and the excess
divisors $V(G_c)$. Under swap collapse ($\Delta_{c,c+1}\subset Z$),
the helper map forces $\Psi_d(\Delta_{c,c+1})\subset\Sigma_{jk}\cap I$.}
\label{fig:method-e2}
\end{figure}

\begin{proof}
Set $\Lambda_c := \prod_{m\ne c} A_m\in\K[y]$ ($c\in\{0,\dots,4\}$) and let
$U:=\{\prod_{m=0}^4 A_m\ne 0\}\subset\K^{26}$ be the open locus on which all
five lower slopes are nonzero. On $U$, every upper face morphism
$\Psi_c:U\to\K^{15}$ is regular, and combining the cleared-face definitions
with the UFD factorization~\eqref{eq:ufd-factor} yields
\begin{equation}\label{eq:cleared-ufd}
  \hat A_c = \Lambda_c\,(A\circ\Psi_c) = G_c\,D,
  \qquad
  \hat B_c = \Lambda_c\,(B\circ\Psi_c) = -G_c\,N
  \qquad (c=0,\dots,4).
\end{equation}
At the layered datum $y_0$, every lower face evaluates to $L_m(y_0)=x_0$, so
$\Lambda_c(y_0)=A(x_0)^4\ne 0$ for all~$c$; in particular $y_0\in U$.

Geometrically, the identities~\eqref{eq:cleared-ufd} give the scheme-theoretic
pullback decomposition
\[
  \Psi_c^{-1}(I)\cap U = \bigl(V(G_c)\cup Z\bigr)\cap U.
\]
The base locus $I=\{A=B=0\}\subset\K^{15}$ has codimension~$2$, whereas
$V(G_c)=\{G_c=0\}\subset\K^{26}$ is an \emph{excess divisorial component}
(codimension~$1$) produced when pulling back a codimension-$2$ locus along a
face map $\Psi_c$ that fails to be smooth. Smoothness at an onto face $c_0$
preserves depth~$2$ and therefore kills the excess divisor $V(G_{c_0})$
at~$y_0$ (Figure~\ref{fig:method-e2}).

\paragraph{Part~\textup{(a)}: Unit transfer (Theorem~U).}
Because $A,B\in\K[X_v:v\ne t]$ are coprime polynomials vanishing at
$Y_0=\Psi_{c_0}(y_0)\in I$, they remain coprime non-units in the local UFD
$\mathcal{O}_{\K^{15},Y_0}$: an irreducible common divisor would generate a
height-$1$ prime contracting to a principal height-$1$ prime of
$\K[X_v:v\ne t]$ dividing both $A$ and~$B$. Hence $(A,B)$ is a regular sequence
of length~$2$ in $\mathcal{O}_{\K^{15},Y_0}$.

Because face $c_0$ is onto at $y_0$, its differential
$J_{c_0}=d\Psi_{c_0}(y_0):\K^{26}\to\K^{15}$ is surjective, so $\Psi_{c_0}$ is
smooth at~$y_0$. By the formal inverse function theorem, the induced pullback
$\Psi_{c_0}^*:\widehat{\mathcal{O}}_{\K^{15},Y_0}\to\widehat{\mathcal{O}}_{\K^{26},y_0}$
identifies $\widehat{\mathcal{O}}_{\K^{26},y_0}$ with a formal power series
ring in $11$ indeterminates over $\widehat{\mathcal{O}}_{\K^{15},Y_0}$. Since
both completion $\mathcal{O}_{\K^{15},Y_0}\to\widehat{\mathcal{O}}_{\K^{15},Y_0}$
and $\Psi_{c_0}^*$ are faithfully flat (Figure~\ref{fig:method-e2}\textup{(b)}),
their composite is flat and transports $(A,B)$ to a length-$2$ regular sequence
$(A\circ\Psi_{c_0},\,B\circ\Psi_{c_0})$ in the integral domain
$\widehat{\mathcal{O}}_{\K^{26},y_0}$.

In any integral domain, a common divisor $h$ of a length-$2$ regular sequence
$(f,g)$ must be a unit:
\begin{align*}
  f = h u,\; g = h v
  &\implies g u = f v \in (f)
   \implies u = f w = h u w \quad\text{for some } w, \\
  &\implies h w = 1 \quad\text{(cancelling } u\ne 0\text{ in the domain).}
\end{align*}
In $\widehat{\mathcal{O}}_{\K^{26},y_0}$, the clearing factor satisfies
$\Lambda_{c_0}(y_0)=A(x_0)^4\ne 0$ and is therefore a unit. By~\eqref{eq:cleared-ufd},
$G_{c_0}$ divides both $A\circ\Psi_{c_0}$ and $B\circ\Psi_{c_0}$ in
$\widehat{\mathcal{O}}_{\K^{26},y_0}$, so $G_{c_0}$ is a unit there, i.e.,
$G_{c_0}(y_0)\ne 0$.

Now let $F=\alpha A+\beta B$ be any nonzero pencil member, with $F(Y_0)=0$ and
lowest homogeneous Taylor form $P_F$ of order $r_F\ge 1$ at~$Y_0$. Combining
\eqref{eq:cleared-ufd} for an arbitrary face $d$ and the onto face $c_0$
eliminates the common factor $\alpha D-\beta N$:
\[
  \alpha\hat A_d + \beta\hat B_d = G_d(\alpha D - \beta N)
  \implies
  (\alpha\hat A_d + \beta\hat B_d)\,G_{c_0}
  = (\alpha\hat A_{c_0} + \beta\hat B_{c_0})\,G_d
\]
in $\K[y]$. Expanding this polynomial identity along the formal path
$y(\varepsilon)=y_0+\varepsilon\eta$ in $\K[\eta][[\varepsilon]]$ gives
\[
  \Lambda_d\bigl(y(\varepsilon)\bigr)\,F\bigl(\Psi_d(y(\varepsilon))\bigr)\,G_{c_0}\bigl(y(\varepsilon)\bigr)
  = \Lambda_{c_0}\bigl(y(\varepsilon)\bigr)\,F\bigl(\Psi_{c_0}(y(\varepsilon))\bigr)\,G_d\bigl(y(\varepsilon)\bigr).
\]
Because $\Psi_d(y(\varepsilon))=Y_0+\varepsilon J_d\eta+O(\varepsilon^2)$, the
leading terms of the three factors for face $d$ (and analogously for~$c_0$) are
\begin{align*}
  \Lambda_d\bigl(y(\varepsilon)\bigr) &= A(x_0)^4 + O(\varepsilon), \\
  F\bigl(\Psi_d(y(\varepsilon))\bigr) &= \varepsilon^{r_F} P_F(J_d\eta) + O(\varepsilon^{r_F+1}), \\
  G_d\bigl(y(\varepsilon)\bigr) &= G_d(y_0) + O(\varepsilon).
\end{align*}
Equating coefficients of $\varepsilon^{r_F}$ on both sides yields
\[
  A(x_0)^4\,G_{c_0}(y_0)\,(P_F\circ J_d)
  = A(x_0)^4\,G_d(y_0)\,(P_F\circ J_{c_0}).
\]
Dividing by the nonzero scalar $A(x_0)^4 G_{c_0}(y_0)$ establishes
\eqref{eq:unit-transfer} with $e_d := G_d(y_0)/G_{c_0}(y_0)$ manifestly
independent of $(\alpha,\beta)$. Since $J_{c_0}$ is surjective over the
infinite field $\K$, $P_F\not\equiv 0$ implies $P_F\circ J_{c_0}\not\equiv 0$,
and hence $P_F\circ J_d\not\equiv 0$ if and only if $e_d\ne 0$.

\paragraph{Part~\textup{(b)}: Adjacent-swap dichotomy (Theorem~S).}
Let $\sigma$ be the involution swapping the adjacent directions $c$ and $c+1$
in $\{0,1,2,3,4\}$. Its fixed locus $\Delta_{c,c+1}\subset\K^{26}$ is a
$19$-dimensional linear subspace (consisting of $12$ fixed vertices and $7$
swapped pairs of weight $\le 3$), so its coordinate ring $\K[\Delta_{c,c+1}]$
is an integral domain.

Because $c$ and $c+1$ are adjacent, the order-preserving face embeddings
$d_c,d_{c+1}:\{0,1,2,3\}\to\{0,1,2,3,4\}$ satisfy
\[
  \sigma\circ d_c = d_{c+1},
  \qquad
  \sigma\bigl(d_c(v)\cup\{c\}\bigr) = d_{c+1}(v)\cup\{c+1\}
  \qquad (v\in V_4).
\]
On $\Delta_{c,c+1}$, the lower faces $L_c$ and $L_{c+1}$ therefore receive
identical inputs, giving $A_c=A_{c+1}$, $B_c=B_{c+1}$, $z_c=z_{c+1}$, and
$\Lambda_c=\Lambda_{c+1}$. Likewise, every direct slot $y_{d_c(v)\cup\{c\}}$
and every lag slot $z_{d_c(q)}$ (since $d_c(q)=d_{c+1}(q)$ for $q\ne c$, while
$d_c(c)=c+1$ and $d_{c+1}(c)=c$) of $\Psi_c$ matches the corresponding slot of
$\Psi_{c+1}$, \emph{without} assuming any symmetry of~$Q$. Thus
$\Psi_c=\Psi_{c+1}$, $\hat A_c=\hat A_{c+1}$, and $\hat B_c=\hat B_{c+1}$ on
$\Delta_{c,c+1}$.

Substituting~\eqref{eq:cleared-ufd} into $\hat A_c=\hat A_{c+1}$ and
$\hat B_c=\hat B_{c+1}$ yields
\[
  (G_c - G_{c+1})\,D = 0,
  \qquad
  (G_c - G_{c+1})\,N = 0
  \qquad\text{in }\K[\Delta_{c,c+1}].
\]
Since $\K[\Delta_{c,c+1}]$ is a domain, one of two alternatives must hold:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Transfer link:} $G_c=G_{c+1}$ identically on $\Delta_{c,c+1}$
  (faces $c$ and $c+1$ are linked). Because the layered datum $y_0$ is
  symmetric across all five directions, $y_0\in\Delta_{c,c+1}$, so
  $G_c(y_0)=G_{c+1}(y_0)$ and hence $e_c=e_{c+1}$.
\item \emph{Swap collapse:} $D=N=0$ identically on $\Delta_{c,c+1}$,
  i.e., $\Delta_{c,c+1}\subset Z$. By~\eqref{eq:cleared-ufd}, every face
  $d\in\{0,\dots,4\}$ then satisfies
  \[
    \Lambda_d\,(A\circ\Psi_d) = G_d D = 0,
    \qquad
    \Lambda_d\,(B\circ\Psi_d) = -G_d N = 0
    \qquad\text{on }\Delta_{c,c+1}.
  \]
  Because $\Lambda_d(y_0)=A(x_0)^4\ne 0$, the open subset
  $U_d:=\{\Lambda_d\ne 0\}\cap\Delta_{c,c+1}$ is dense in $\Delta_{c,c+1}$,
  forcing $\Psi_d(U_d)\subset I$ for every $d\in\{0,\dots,4\}$.
\end{itemize}

\paragraph{Part~\textup{(c)}: First-order link criteria \textup{(L1)--(L3)}.}
Suppose toward a contradiction that swap collapse $\Delta_{c,c+1}\subset Z$
holds, so for each
$d\in\{0,\dots,4\}$ the image closure $V_d:=\overline{\Psi_d(U_d)}$ on
$U_d=\{\Lambda_d\ne 0\}\cap\Delta_{c,c+1}$ lies inside~$I$. Since
$\operatorname{char}\K=0$, the generic rank of $d(\Psi_d|_{U_d})$ over the
function field $\K(\Delta_{c,c+1})$ equals the transcendence degree of its
coordinate functions, namely $\dim V_d$. Specializing at $y_0\in U_d$ cannot increase the rank of a Jacobian matrix, so
\[
  \rank\bigl(J_d|_{T\Delta_{c,c+1}}\bigr) \le \dim V_d
  \qquad\text{and, taking } d=c,\qquad
  \rank\bigl(J_c|_{T\Delta_{c,c+1}}\bigr) \le \dim V_c \le \dim I \le 13,
\]
which refutes~\textup{(L1)}.

For~\textup{(L2)} and~\textup{(L3)}, consider a helper face
$d\notin\{c,c+1\}$. Swapping directions $c$ and $c+1$ in the five-cube induces
a swap of two adjacent directions $j,k$ inside the four-cube face $\Psi_d$, so
$\Psi_d(U_d)$ lands in the $11$-dimensional fixed subspace
$\Sigma_{jk}\subset\K^{15}$ (Figure~\ref{fig:method-e2}\textup{(a)}). Since
$x_0\in\Sigma_{jk}$ has $A(x_0)\ne 0$, the polynomial $A|_{\Sigma_{jk}}$ is not
identically zero on the irreducible $11$-dimensional space $\Sigma_{jk}$.
Consequently,
\[
  \dim V_d \le \dim(\Sigma_{jk}\cap I)
           \le \dim\bigl(\Sigma_{jk}\cap\{A=0\}\bigr) \le 10.
\]
This contradicts both dominance onto $\Sigma_{jk}$ in~\textup{(L2)} (which
requires $\dim V_d=11$) and the rank condition in~\textup{(L3)} (which gives
$11\le\rank(J_d|_{T\Delta_{c,c+1}})\le\dim V_d\le 10$).
\end{proof}

\subsection{Method R: Regularity cascade and hyperplane rational rigidity}
\label{sec:method-r}

Geometrically, the five-cube consistency identities
$\tau\circ\Psi_0=\dots=\tau\circ\Psi_4$ assert that the rational map $\tau$
factors through the coequalizer of the multi-span $\{(\Psi_c,\Psi_d)\}$. To
formalize infinitesimal descent along this multi-span at a layered datum $y_0$,
we introduce the following notions.

\begin{definition}[Onto faces, usable faces, and invariance closure]
\label{def:invariance-closure}
At a regular layered datum $y_0\in\K^{26}$ with upper image
$Y_0=\Psi_c(y_0)\in I=\{A=B=0\}$ and differentials
$J_c=d\Psi_c(y_0):\K^{26}\to\K^{15}$ ($c=0,\dots,4$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Onto faces:} Face $c$ is \emph{onto} at $y_0$ if $J_c$ is
  surjective ($\rank J_c=15$), and we set
  $\Dom := \{c\in\{0,\dots,4\} : \rank J_c=15\}$.
\item \emph{Usable faces:} Face $d\in\{0,\dots,4\}$ is \emph{usable} at $y_0$
  if $P_F\circ J_d\not\equiv 0$ for every nonzero pencil member
  $F=\alpha A+\beta B$, where $P_F$ is the lowest homogeneous Taylor form of
  $F$ at $Y_0$. (Whenever $\Dom\ne\emptyset$ with anchor $c_0\in\Dom$,
  Theorem~\ref{thm:method-e2}\textup{(a)} shows that face $d$ is usable if and
  only if $e_d=G_d(y_0)/G_{c_0}(y_0)\ne 0$.)
\item \emph{Invariance closure and annihilator:} More generally, given linear
  maps $J_i:\K^m\to\K^n$ indexed by subsets $\Dom\subseteq S_f$ with $J_i$
  surjective for every $i\in\Dom$, the \emph{invariance closure}
  $N^*(\Dom,S_f)\subset\K^n$ is the smallest linear subspace $U\subset\K^n$
  closed under the span-transport rule
  \[
    J_j(v)\in U \implies J_i(v)\in U
    \qquad\text{for all } i\in\Dom,\; j\in S_f,\; v\in\K^m.
  \]
  Its \emph{annihilator} is
  $W(\Dom,S_f):=\ann(N^*(\Dom,S_f))=N^*(\Dom,S_f)^\perp\subset(\K^n)^*$;
  dually, $W(\Dom,S_f)$ is the largest subspace $W\subset(\K^n)^*$ satisfying
  $J_i^*(W)\subseteq J_j^*(W)$ for all $i\in\Dom$ and $j\in S_f$.
\end{enumerate}
\end{definition}

\begin{theorem}[Arbitrary-order regularity cascade (Theorem~R)]\label{thm:method-r}
Let $A,B\in\K[z_1,\dots,z_n]$ be coprime with $A(0)=B(0)=0$, and let
$F_i\in\K[\eta][[\varepsilon]]^n$ ($i\in S_f$) be formal paths with
$F_i(0)=0$, linear part $J_i$, and cross identities
$B(F_i)A(F_j)=B(F_j)A(F_i)$ for $i,j\in S_f$. Assume that each $i\in\Dom$ has
surjective $J_i$, that each $j\in S_f$ is usable for the lower-order member of
$(A,B)$, and that $\dim W(\Dom,S_f)\le 1$ (equivalently, $N^*(\Dom,S_f)$
contains a hyperplane). Then no such $(A,B)$ exists.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=4.6em, row sep=2.8em]
  \K^n \arrow[d, "T_{J_j v}"']
    & \K^m \arrow[l, "J_j"'] \arrow[r, "J_i"] \arrow[d, "T_v"]
    & \K^n \arrow[d, "T_{J_i v}"]
      \arrow[l, bend right=32, dashed, "\sigma_i"'] \\
  \K^n
    & \K^m \arrow[l, "J_j"'] \arrow[r, "J_i"]
    & \K^n
\end{tikzcd}
\caption{Span-transport equivariance for $(i,j)\in\Dom\times S_f$ and
$v\in\K^m$ (Step~2 of Theorem~\ref{thm:method-r}). Vertical arrows are
translations $T_e(z)=z+e$, so both squares commute, while surjectivity of $J_i$
supplies a linear right inverse $\sigma_i:\K^n\to\K^m$ with
$J_i\circ\sigma_i=\mathrm{id}_{\K^n}$. Pullback along $J_j$, comparison via
the pair identity~\eqref{eq:pair-id-proof}, and pushdown along $\sigma_i$
transport polynomial-difference directions from $J_j(v)$ to $J_i(v)$.}
\label{fig:span-transport}
\end{figure}

\begin{proof}
Let $\mathfrak m=(z_1,\dots,z_n)\subset\K[z_1,\dots,z_n]$ be the maximal ideal
at the origin. Since $A,B$ are coprime and vanish at~$0$, both are nonzero
(if either vanished, coprimality would force the other to be a unit). Swapping
$A$ and $B$ if needed, assume $1\le a:=\ord_0(A)\le\ord_0(B)$, and let $L$ be
the nonzero homogeneous degree-$a$ lowest form of~$A$; by usability,
$L\circ J_j\not\equiv 0$ for all $j\in S_f$.

For any polynomial $P\in\mathfrak m^r$ with degree-$r$ homogeneous part $P_r$,
expanding along $F_i(\eta,\varepsilon)=\varepsilon J_i(\eta)+O(\varepsilon^2)$
in $\K[\eta][[\varepsilon]]^n$ gives
\[
  P(F_i) = \varepsilon^r u_i,
  \qquad
  u_i\in\K[\eta][[\varepsilon]],
  \qquad
  u_i|_{\varepsilon=0} = P_r\circ J_i.
\]
We construct by induction on $k\ge 0$ polynomials $t_k\in\K[z]$ such that the
residual $R_k := B - t_k A$ lies in $\mathfrak m^{a+k}$. For $k=0$, take
$t_0=0$ since $\ord_0(B)\ge a$.
Given $t_k$, let $H$ be the homogeneous degree-$(a+k)$ part of $R_k$. If $H=0$,
then $R_k\in\mathfrak m^{a+k+1}$ already and we simply set $t_{k+1}:=t_k$.
Assume henceforth that $H\ne 0$.

\paragraph{Step~1: Extracting the pair identity.}
We replace $B$ by the residual $R_k$ and pass to lowest order in~$\varepsilon$.
Substituting $B=R_k+t_k A$ into $B(F_i)A(F_j)=B(F_j)A(F_i)$ ($i,j\in S_f$)
gives
\[
  R_k(F_i)\,A(F_j) - R_k(F_j)\,A(F_i)
  = A(F_i)\,A(F_j)\,\bigl(t_k(F_j) - t_k(F_i)\bigr)
\]
in $\K[\eta][[\varepsilon]]$. Write $A(F_i)=\varepsilon^a u_i$,
$A(F_j)=\varepsilon^a u_j$, $R_k(F_i)=\varepsilon^{a+k} v_i$, and
$R_k(F_j)=\varepsilon^{a+k} v_j$, where $u_i|_{\varepsilon=0}=L\circ J_i$,
$v_i|_{\varepsilon=0}=H\circ J_i$, and likewise for~$j$. Cancelling
$\varepsilon^{2a}$ in the integral domain $\K[\eta][[\varepsilon]]$ yields
\[
  \varepsilon^k\,(v_i u_j - v_j u_i)
  = u_i u_j\,\bigl(t_k(F_j) - t_k(F_i)\bigr).
\]
Because $u_i|_{\varepsilon=0}=L\circ J_i$ and $u_j|_{\varepsilon=0}=L\circ J_j$
are nonzero, the prime element $\varepsilon$ divides neither $u_i$ nor $u_j$.
Hence $\varepsilon^k$ must divide $t_k(F_j)-t_k(F_i)$, so
$t_k(F_j)-t_k(F_i)=\varepsilon^k\delta$ for some
$\delta\in\K[\eta][[\varepsilon]]$. Cancelling $\varepsilon^k$ and evaluating
at $\varepsilon=0$ with $\pi:=\delta|_{\varepsilon=0}\in\K[\eta]$ yields the
pair identity
\begin{equation}\label{eq:pair-id-proof}
  (H\circ J_i)(L\circ J_j) - (H\circ J_j)(L\circ J_i)
  = (L\circ J_i)(L\circ J_j)\,\pi.
\end{equation}

\paragraph{Step~2: Polynomial-difference transport along $N^*(\Dom,S_f)$.}
For $e\in\K^n$, write $T_e(z):=z+e$ for translation and
$(T_e P)(z):=P(z+e)$ for its action on polynomials. Call $e\in\K^n$ a
\emph{polynomial-difference direction} for $(H,L)$ if
$L(T_e L)\mid (T_e H)L-H(T_e L)$ in $\K[z]$ (heuristically, the shifted ratio
$T_e(H/L)-H/L$ has no denominator and lies in $\K[z]$), and set
\[
  U := \bigl\{e\in\K^n : \forall\,c\in\K,\;
       c e\text{ is a polynomial-difference direction for }(H,L)\bigr\}.
\]
Clearly $0\in U$ and $U$ is closed under scaling. To verify closure under
addition, suppose $e_1,e_2$ are polynomial-difference directions with quotients
$q_1,q_2\in\K[z]$:
\[
  (T_{e_1} H)L - H(T_{e_1} L) = L(T_{e_1} L)\,q_1,
  \qquad
  (T_{e_2} H)L - H(T_{e_2} L) = L(T_{e_2} L)\,q_2.
\]
Applying $T_{e_1}$ to the second identity (using $T_{e_1}\circ T_{e_2}=T_{e_1+e_2}$),
multiplying by~$L$, and adding $T_{e_1+e_2} L$ times the first cancels the
cross terms $\pm (T_{e_1} H)L(T_{e_1+e_2} L)$:
\begin{align*}
  (T_{e_1+e_2} H)L(T_{e_1} L) - (T_{e_1} H)L(T_{e_1+e_2} L)
    &= L(T_{e_1} L)(T_{e_1+e_2} L)\,(T_{e_1} q_2), \\
  (T_{e_1} H)L(T_{e_1+e_2} L) - H(T_{e_1} L)(T_{e_1+e_2} L)
    &= L(T_{e_1} L)(T_{e_1+e_2} L)\,q_1, \\[3pt]
  \implies\quad
  \bigl((T_{e_1+e_2} H)L - H(T_{e_1+e_2} L)\bigr)\,(T_{e_1} L)
    &= L(T_{e_1+e_2} L)(T_{e_1} L)\,(q_1 + T_{e_1} q_2).
\end{align*}
Cancelling $T_{e_1} L\ne 0$ in $\K[z]$ shows that $e_1+e_2$ is again a
polynomial-difference direction, so $U$ is a linear subspace of $\K^n$.

Next we show that $U$ is closed under the span-transport rule of
Figure~\ref{fig:span-transport}. Fix $i\in\Dom$, $j\in S_f$, and $v\in\K^m$
with $J_j(v)\in U$. Fixing any $c\in\K$ and replacing $v$ by $c v$, choose
$q\in\K[z]$ such that
\[
  (T_{J_j v} H)L - H(T_{J_j v} L) = L(T_{J_j v} L)\,q.
\]
Abbreviate $H_i:=H\circ J_i$, $L_i:=L\circ J_i$, $H_j:=H\circ J_j$, and
$L_j:=L\circ J_j$, and chase Figure~\ref{fig:span-transport} in three moves:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=3pt]
\item \emph{Pull back along $J_j$:} By the left equivariance square
  $T_v(P\circ J_j)=(T_{J_j v} P)\circ J_j$, we obtain
  \[
    (T_v H_j)L_j - H_j(T_v L_j) = L_j(T_v L_j)\,(q\circ J_j).
  \]
\item \emph{Jump from $j$ to $i$ via~\eqref{eq:pair-id-proof}:} Combine the
  $T_v$-translate of~\eqref{eq:pair-id-proof} (multiplied by $L_i L_j$), minus
  \eqref{eq:pair-id-proof} (multiplied by $(T_v L_i)(T_v L_j)$), plus the
  $J_j$-pullback above (multiplied by $L_i(T_v L_i)$). Every term involving
  $H_j$ or $T_v H_j$ cancels:
  \begin{align*}
    \bigl((T_v H_i)L_i - H_i(T_v L_i)\bigr)\,L_j(T_v L_j)
    &= \bigl((T_v H_i)(T_v L_j) - (T_v H_j)(T_v L_i)\bigr)\,L_i L_j \\
    &\quad - (H_i L_j - H_j L_i)\,(T_v L_i)(T_v L_j) \\
    &\quad + \bigl((T_v H_j)L_j - H_j(T_v L_j)\bigr)\,L_i(T_v L_i) \\
    &= L_i(T_v L_i)L_j(T_v L_j)\,\bigl((q\circ J_j) + T_v\pi - \pi\bigr).
  \end{align*}
  Cancelling the nonzero factor $L_j(T_v L_j)$ in $\K[\eta]$ gives
  \[
    (T_v H_i)L_i - H_i(T_v L_i)
    = L_i(T_v L_i)\,\bigl((q\circ J_j) + T_v\pi - \pi\bigr).
  \]
\item \emph{Push down via a right inverse $\sigma_i$:} Because $i\in\Dom$, the
  map $J_i:\K^m\to\K^n$ is surjective and admits a linear right inverse
  $\sigma_i:\K^n\to\K^m$ with $J_i\circ\sigma_i=\mathrm{id}_{\K^n}$. By the
  right equivariance square of Figure~\ref{fig:span-transport},
  \[
    (T_v(P\circ J_i))\circ\sigma_i
    = \bigl((T_{J_i v} P)\circ J_i\bigr)\circ\sigma_i
    = T_{J_i v} P
    \qquad (P\in\{H,L\}).
  \]
  Pulling the $J_i$-identity back along $\sigma_i$ yields
  \[
    (T_{J_i v} H)L - H(T_{J_i v} L) = L(T_{J_i v} L)\,\tilde q,
    \qquad
    \tilde q := \bigl((q\circ J_j) + T_v\pi - \pi\bigr)\circ\sigma_i\in\K[z].
  \]
\end{enumerate}
Hence $J_i(v)\in U$. By minimality of $N^*(\Dom,S_f)$, we conclude that
$N^*(\Dom,S_f)\subseteq U$.

\paragraph{Step~3: Coprime reduction and divisibility $L\mid H$.}
Factor out $G:=\gcd(H,L)$ in the UFD $\K[z]$ to write
\[
  H = G H', \qquad L = G L', \qquad \gcd(H',L') = 1.
\]
Since $H,L$ are homogeneous of degrees $a+k$ and $a$, all three factors are
homogeneous with $\deg H'=\deg L'+k\ge\deg L'$. For every
$e\in N^*(\Dom,S_f)\subseteq U$, substituting $(H,L)=(GH',GL')$ into the
polynomial-difference identity and cancelling $G(T_e G)\ne 0$ gives
\[
  (T_e H')L' - H'(T_e L') = L'(T_e L')\,q_e
  \qquad\text{for some } q_e\in\K[z].
\]
Consequently $L'\mid H'(T_e L')$ and $T_e L'\mid (T_e H')L'$. Coprimality of
$(H',L')$ and of $(T_e H',T_e L')$ forces $L'\mid T_e L'$ and $T_e L'\mid L'$,
so $T_e L'=c L'$ for some scalar $c\in\K^\times$. Comparing the top-degree
homogeneous parts in
\[
  L'(z+e) = L'(z) + (\text{lower degree in } z) = c\,L'(z)
\]
forces $c=1$. Thus $L'$ is strictly translation-invariant along $N^*(\Dom,S_f)$,
and cancelling $L'$ yields
\[
  T_e L' = L',
  \qquad
  T_e H' - H' = L'\,q_e
  \qquad\text{for all } e\in N^*(\Dom,S_f).
\]

Suppose toward a contradiction that $d':=\deg L'\ge 1$. Then
$\deg H'=d'+k\ge 1$, so both homogeneous polynomials vanish at the origin:
$L'(0)=H'(0)=0$. Evaluating the two displayed relations at $z=0$ gives
\[
  L'(e) = L'(0) = 0,
  \qquad
  H'(e) = H'(0) + L'(0)\,q_e(0) = 0
  \qquad\text{for all } e\in N^*(\Dom,S_f).
\]
Because $\dim W(\Dom,S_f)\le 1$, the subspace
$N^*(\Dom,S_f)=W(\Dom,S_f)^\perp$ reduces $(H',L')$ to at most one coordinate
in $W(\Dom,S_f)$:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item if $N^*(\Dom,S_f)=\K^n$, then $L'\equiv 0$, impossible;
\item if $N^*(\Dom,S_f)=\ker\lambda$ for a nonzero linear form
  $\lambda\in(\K^n)^*$ spanning $W(\Dom,S_f)$, then vanishing on $\ker\lambda$
  over the infinite field $\K$ forces $\lambda\mid L'$ and $\lambda\mid H'$,
  contradicting $\gcd(H',L')=1$.
\end{itemize}
Thus $d'=0$, so $L'\in\K^\times$ and $L=GL'\mid GH'=H$. Writing $H=q_k L$
($q_k$ homogeneous of degree~$k$) and setting $t_{k+1}:=t_k+q_k$, we obtain
\[
  B - t_{k+1} A = (R_k - H) - q_k(A - L) \in \mathfrak m^{a+k+1},
\]
completing the induction.

\paragraph{Step~4: Contradiction via Krull's intersection theorem.}
By induction, $B-t_k A\in\mathfrak m^{a+k}\subset\mathfrak m^k$ for all
$k\ge 0$. Hence the image $\bar B$ of $B$ in the finitely generated
$\K[z]$-module $M:=\K[z]/(A)$ satisfies
\[
  \bar B \in \bigcap_{k\ge 0} \mathfrak m^k M.
\]
By Krull's intersection theorem, there exists $r\in\mathfrak m$ with
$(1-r)\bar B=0$ in $M$, i.e., $A\mid(1-r)B$ in $\K[z]$. Coprimality
$\gcd(A,B)=1$ forces $A\mid 1-r$, and evaluating at~$0$ yields
$0=A(0)\mid 1-r(0)=1$, a contradiction.
\end{proof}

When $\Dom=\emptyset$ but all five Jacobians share one image hyperplane
$H=\ker h\subset\K^{15}$, the exact same span-transport mechanism yields
rational rigidity on~$H$.

\begin{lemma}[Hyperplane rational rigidity]
\label{lem:rat-rigidity}
Suppose $J_0,\dots,J_4:\K^{26}\to H$ are surjective onto a hyperplane
$H\subset\K^{15}$ and $\sum_{c\ne d} J_d(\ker J_c)=H$ for a target $d$. Over
any characteristic-zero base field $K_0$, any rational function $R=U/V$ on $H$
satisfying $R\circ J_0 = R\circ J_1 = \dots = R\circ J_4$ is constant in $K_0$.
In particular, if homogeneous restrictions $U|_H,V|_H$ of distinct degrees
satisfy proportional cross pullbacks, one of them vanishes identically on $H$
(so $h\mid U$ or $h\mid V$).
\end{lemma}

\begin{proof}
Write $R=U/V$ with $U,V\in K_0[H]$ and $V\not\equiv 0$, and keep the
translation notation $(T_e P)(z):=P(z+e)$ on $K_0[H]$. Because every
$J_c:\K^{26}\to H$ is surjective, $V\circ J_c\not\equiv 0$ for all~$c$, so the
consistency condition $R\circ J_0=\dots=R\circ J_4$ is equivalent to the
polynomial cross identities
\begin{equation}\label{eq:hyperplane-cross}
  (U\circ J_d)(V\circ J_c) = (U\circ J_c)(V\circ J_d)
  \qquad (c=0,\dots,4).
\end{equation}

Define the translation-invariance set
\[
  \Gamma := \bigl\{e\in H : (T_e U)V = U(T_e V)\text{ in } K_0[H]\bigr\}.
\]
This is the homogeneous ($q=0$) specialization of the polynomial-difference
subspace from Step~2 of Theorem~\ref{thm:method-r}, now on the shared image
hyperplane~$H$; by the exact same telescoping cancellation (with $q_1=q_2=0$),
$\Gamma$ contains~$0$ and is closed under addition.

We now run the same span-transport step for each pair $(d,c)$ with $c\ne d$.
Fix $v\in\ker J_c$. Since $J_c(v)=0$, translating~\eqref{eq:hyperplane-cross}
by $v$ leaves $U\circ J_c$ and $V\circ J_c$ fixed:
\[
  T_v(U\circ J_d)\,(V\circ J_c) = (U\circ J_c)\,T_v(V\circ J_d).
\]
Multiplying by $V\circ J_d$, substituting~\eqref{eq:hyperplane-cross} for
$(U\circ J_c)(V\circ J_d)$, and cancelling the nonzero factor $V\circ J_c$
gives
\[
  \bigl((T_{J_d v} U)V\bigr)\circ J_d
  = \bigl(U(T_{J_d v} V)\bigr)\circ J_d.
\]
Because $J_d:\K^{26}\to H$ is surjective, pullback along $J_d$ is injective
(equivalently, push down along a linear right inverse $\sigma_d:H\to\K^{26}$ as
in Figure~\ref{fig:span-transport}), so $J_d(v)\in\Gamma$.

Since $J_d(\ker J_c)\subseteq\Gamma$ for every $c\ne d$ and $\Gamma$ is closed
under addition, the spanning hypothesis forces
\[
  H = \sum_{c\ne d} J_d(\ker J_c) \subseteq \Gamma \subseteq H,
\]
whence $\Gamma=H$. Because $\operatorname{char} K_0=0$ (hence $K_0$ is
infinite) and $V\not\equiv 0$, choose $w_0\in H$ with $V(w_0)\ne 0$ and put
$\alpha:=U(w_0)/V(w_0)\in K_0$. For every $z\in H$, evaluating
$(T_{z-w_0}U)V=U(T_{z-w_0}V)$ at $w_0$ gives $U(z)=\alpha V(z)$, so
$U=\alpha V$ in $K_0[H]$ and $R=\alpha\in K_0$ is constant.

For the final assertion, suppose $U|_H,V|_H$ are homogeneous of distinct
degrees and satisfy proportional cross pullbacks. If $V|_H\equiv 0$, then $V$
vanishes on $H=\ker h$, so $h\mid V$. Otherwise $V|_H\not\equiv 0$, and the
first part applied to $R=U|_H/V|_H$ gives $U|_H=\alpha V|_H$ for some
$\alpha\in K_0$; comparing homogeneous degrees forces $\alpha=0$, so
$U|_H\equiv 0$ and hence $h\mid U$.
\end{proof}

\subsection{Method B: Indeterminacy bootstrap, field intersection, and normal comparison}
\label{sec:method-b}

When swap collapse $\Delta_{c,c+1}\subset Z$ blocks a transfer link between
faces $c$ and $c+1$, Method~B propagates constraints from $\Delta_{c,c+1}$ into
a $24$-dimensional component of $Z=\{N=D=0\}$.

\begin{proposition}[Method B primitives]
\label{prop:method-b}
The following primitives hold over any algebraically closed field $\K$ of
characteristic zero:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item \emph{Indeterminacy bootstrap (Theorem~P):} On any open chart $O_c$ where
  $y\mapsto(\Psi_c(y),R_c(y))$ is an open immersion into $\K^{15}\times\K^{11}$,
  $Z\cap O_c = \Psi_c^{-1}(I)\cap O_c$, and every defined upper face $\Psi_d$
  maps $Z$ into $I$. If an irreducible $13$-dimensional image
  $V=\overline{\Psi_c(\Delta_{c,c+1})}\subset I$ meets $O_c$, then $V$ is a
  component of $I$, $\mathcal Z=\overline{\Psi_c^{-1}(V)\cap O_c}\subset Z$ is
  irreducible of dimension~$24$, and $\overline{\Psi_{c+1}(\mathcal Z)}=V$
  (no component jump).
\item \emph{Coordinate-field algebraic closure intersection:}
  In characteristic zero, for subsets $S_1,\dots,S_k$ of one algebraically
  independent family over $\K$, writing $\acl_\K(S)$ for the relative algebraic
  closure of $\K(S)$ in the ambient function field,
  $\bigcap_{j=1}^k \acl_\K(S_j) = \acl_\K\bigl(\bigcap_{j=1}^k S_j\bigr)$.
\item \emph{Height-$1$ normal comparison:}
  If two rational functions $f,g$ regular at $x_0$ vanish on an irreducible
  hypersurface through $x_0$ and $df(x_0)\ne 0$, then $df(x_0)$ and $dg(x_0)$
  are proportional.
\end{enumerate}
\end{proposition}

\subsection{Method L: Multiaffine layer-degree exhaustion and factor divisibility}
\label{sec:method-l}

\begin{proposition}[Layer-degree exhaustion]
\label{prop:method-l}
Let $F\in\K[b,s,w,l]$ be multiaffine on the $15$ non-top slots, with layered
restriction
$F|_{\mathrm{lay}}(u_0,u_1,u_2,u_3):=F(u_0;u_1\mathbf{1};u_2\mathbf{1};u_3\mathbf{1})$.
Let $\varphi(u_2)=p(u_2)/q(u_2)$ be a reduced rational function with
$E(u_2,u_3)=q(u_2)u_3-p(u_2)$ irreducible.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item If $\ord_{Y_0}(F)\ge 4$ at every generic point $Y_0=(u_0;u_1\mathbf{1};
  u_2\mathbf{1};\varphi(u_2)\mathbf{1})$ of $H=V(E)$, then
  $E(u_2,u_3)^4 \mid F|_{\mathrm{lay}}$. Since $\deg_{u_3}(F|_{\mathrm{lay}})\le 4$,
  the quotient $F|_{\mathrm{lay}}/E^4$ is independent of $u_3$.
\item If $\varphi\equiv c_0$ is constant and $\ord_{Y_0}(F)\ge 5$ generically
  on $H=\{u_3=c_0\}$, then $(u_3-c_0)^4 \mid (\partial_{l_q} F)|_{\mathrm{lay}}$
  for every $q\in\{0,1,2,3\}$. Because $\partial_{l_q} F$ involves only three
  lag variables, $\deg_{u_3}((\partial_{l_q} F)|_{\mathrm{lay}})\le 3$, forcing
  $(\partial_{l_q} F)|_{\mathrm{lay}}\equiv 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $R:=\K[u_0,u_1,u_2]$ and $K_R:=\operatorname{Frac}(R)=\K(u_0,u_1,u_2)$, and
view $f(u_3):=F|_{\mathrm{lay}}(u_0,u_1,u_2,u_3)$ as a polynomial in
$R[u_3]\subset K_R[u_3]$.

\paragraph{Part~\textup{(a)}: Generic order~$\ge 4$ forces $E^4\mid F|_{\mathrm{lay}}$.}
Restricting $F$ to the four-dimensional layered subspace cannot decrease
vanishing order, so at every generic point $(u_0,u_1,u_2)$ with $q(u_2)\ne 0$
we have
\[
  \ord_{(u_0,u_1,u_2,\varphi(u_2))}(F|_{\mathrm{lay}}) \ge \ord_{Y_0}(F) \ge 4.
\]
In particular, $\partial_{u_3}^j f\bigl(u_0,u_1,u_2,\varphi(u_2)\bigr)=0$ for
$j=0,1,2,3$ on a nonempty Zariski-open subset of $\K^3$. Clearing powers of
$q(u_2)\not\equiv 0$ turns these into polynomial identities in $R$ holding on a
nonempty open set, hence identically; thus
$f^{(j)}\bigl(\varphi(u_2)\bigr)=0$ in $K_R$ for $j=0,1,2,3$.

Because $\operatorname{char}\K=0$, the Taylor expansion of $f(u_3)$ about
$u_3=\varphi(u_2)\in K_R$ gives divisibility in $K_R[u_3]$:
\[
  \bigl(u_3 - \varphi(u_2)\bigr)^4 \mid f
  \implies
  E(u_2,u_3)^4 = q(u_2)^4\,\bigl(u_3 - \varphi(u_2)\bigr)^4 \mid f
  \qquad\text{in } K_R[u_3].
\]
Since $\varphi=p/q$ is reduced ($\gcd(p,q)=1$ in $\K[u_2]$, hence in the UFD
$R$), the linear polynomial $E(u_2,u_3)=q(u_2)u_3-p(u_2)$ is primitive in
$R[u_3]$. By Gauss's lemma, $E^4$ is also primitive in $R[u_3]$, so
divisibility in $K_R[u_3]$ descends to
\[
  E(u_2,u_3)^4 \mid F|_{\mathrm{lay}}
  \qquad\text{in } R[u_3] = \K[u_0,u_1,u_2,u_3].
\]
Finally, because $F$ is multiaffine and only the four lag slots
$l_0,l_1,l_2,l_3$ receive $u_3$, we have $\deg_{u_3}(F|_{\mathrm{lay}})\le 4$.
Writing $F|_{\mathrm{lay}}=G\cdot E^4$ with $G\in R[u_3]$ and noting that
$q\not\equiv 0$ gives $\deg_{u_3}(E)=1$, either $G=0$ or
\[
  \deg_{u_3}(G) + 4
  = \deg_{u_3}(G) + 4\deg_{u_3}(E)
  = \deg_{u_3}(F|_{\mathrm{lay}})
  \le 4,
\]
forcing $\deg_{u_3}(G)=0$. Hence $G=F|_{\mathrm{lay}}/E^4\in\K[u_0,u_1,u_2]$ is
independent of~$u_3$.

\paragraph{Part~\textup{(b)}: Generic order~$\ge 5$ kills every layered lag derivative.}
Fix $q\in\{0,1,2,3\}$. Differentiation lowers the vanishing order of a
polynomial at a point by at most~$1$, so $\ord_{Y_0}(\partial_{l_q} F)\ge 4$
generically on $H=\{u_3=c_0\}$. Applying part~\textup{(a)} to the multiaffine
polynomial $\partial_{l_q} F$ with $\varphi\equiv c_0$ ($E=u_3-c_0$) yields
\[
  (u_3 - c_0)^4 \mid (\partial_{l_q} F)|_{\mathrm{lay}}
  \qquad\text{in } \K[u_0,u_1,u_2,u_3].
\]
On the other hand, multiaffinity of $F$ means that $\partial_{l_q} F$ is
independent of $l_q$ and multiaffine in only the three remaining lag variables
$\{l_r:r\ne q\}$, whence $\deg_{u_3}\bigl((\partial_{l_q} F)|_{\mathrm{lay}}\bigr)\le 3<4$.
No nonzero polynomial of $u_3$-degree at most~$3$ is divisible by
$(u_3-c_0)^4$, so $(\partial_{l_q} F)|_{\mathrm{lay}}\equiv 0$.
\end{proof}

In tandem, when a pencil lowest form $P_F$ is annihilated by two rank-$14$
faces with distinct prime annihilators $L_1,L_3$ of disjoint variable supports
(all coefficients nonzero), multiaffinity forces $P_F = L_1 L_3 P'_F$ with
$P'_F$ multiaffine in the remaining $9$ variables.

% =====================================================================
\section{Elimination of the ten singular support orbits}\label{sec:sing}
% =====================================================================

By Theorem~\ref{thm:dpv-duality} and Section~\ref{sec:global-reduction}, every
potential $\ECfive$ polynomial reduces to a polynomial $Q$ in the finite
singular stratum $\mathrm{Sing}$ (Definition~\ref{def:sing-dpv}). At a
nondegenerate layered profile $x\in\K^4$ (where $\alpha(x_1,x_2,x_3)\ne 0$ and
$A_{\mathrm{lay}}(x)\ne 0$), write the normalized lower gradient as
\[
 \nu = (0;\ c_0,c_1,c_2,c_3;\ a_{01},a_{02},a_{03},a_{12},a_{13},a_{23};\ g_0,g_1,g_2,g_3),
\]
matching the slot listing of Section~\ref{sec:setting}, with
$\sum_{p=0}^3 c_p = 0$ because $W_0(Q)=0$. Let
\[
 T := \{q\in\{0,1,2,3\} : g_q \not\equiv 0\}
\]
be the weight-$3$ gradient support. Only the identity and full direction
reversal $(v_0,v_1,v_2,v_3)\mapsto (v_3,v_2,v_1,v_0)$ preserve
$\operatorname{Consistent5}$ and the singular stratum. Under direction
reversal, four of the sixteen subsets of $\{0,1,2,3\}$ are self-dual and the
remaining twelve form six conjugate pairs, partitioning $2^{\{0,1,2,3\}}$ into
exactly ten orbits: $|T|=4$ ($\{0,1,2,3\}$), $|T|=3$ ($\{0,2,3\}$, $\{1,2,3\}$),
$|T|=2$ ($\{0,3\}$, $\{0,2\}$, $\{0,1\}$, $\{1,2\}$), $|T|=1$ ($\{0\}$,
$\{1\}$), and $|T|=0$ ($W_3=0$, whose subcases are vanishing full gradient
$G\equiv 0$, vanishing weight-$2$ gradient $W_2=0$, and $\mathbf{a}\not\equiv 0$).
Table~\ref{tab:sing-supports} summarizes the complete elimination of all ten
orbits.

\begin{table}[ht]
\centering\scriptsize
\begin{tabular}{L{0.17\textwidth}L{0.25\textwidth}L{0.48\textwidth}}
\toprule
Support $T$ (mod rev.) & Primary Methods & Mathematical Elimination Mechanism \\
\midrule
$\{0,1,2,3\}$, $G\equiv 0$ & Jacobian-rank bounds, sparse lifts & Full weight-$3$ support exceeds first-order rank bounds; $G\equiv 0$ collapses differentials against full support \\
$\{0,2,3\}$, $\{1,2,3\}$ & $14$D rank bound, invariant covector & Upper image rank exceeds $\dim I\le 13$, or an invariant covector drives an excess-order induction \\
$\{0,3\}$ & Direct two-lag, Method~E2, Thm.~\ref{thm:n01} & Face-$0$ anchor, $(1,2)$--$(3,4)$ symmetry links, and Thm.~\ref{thm:n01} transfer the centered pencil via shared cleared factors; nonconsecutive two-lag projection collapses it to one line \\
$\{0,2\}$ & Direct two-lag, Method~E2, Thm.~\ref{thm:n01} & Same face-$0$ anchor, symmetry links, and Thm.~\ref{thm:n01} make all five cleared factors nonzero; nonconsecutive two-lag projection forces proportional linear lowest forms \\
$\{0,1\}$ & Direct two-lag, Method~E2 & Onto anchors at faces $\{0,1\}$ and face-$0$ symmetry links transfer the centered pencil across all five faces; three-coordinate restriction forces a common linear form \\
\midrule
$\{1,2\}$ & Methods~E2, R, L & Double swap collapse on the core forces $L_1L_3\mid P_F$, $\ord\ge 4$, and layer-degree exhaustion (Thm.~\ref{thm:sing12-core}) \\
$\{0\}$ & Methods~B (Thm.~\ref{thm:n01}), E2, R & Swap collapse $\Delta_{01}\subset Z$ excluded via coordinate-field intersections; all five faces usable with $\dim W\le 1$ \\
$\{1\}$ & Methods~E1, B (Thm.~\ref{thm:n12}), R, slice $\mathcal D_0$ & $\Dom\ne\emptyset$ via normal comparison (Thm.~\ref{thm:n12}); $\Dom=\emptyset$ split by lag Hessian $H$ (Thms.~\ref{thm:sing1-h0}--\ref{thm:sing1-hne0}) \\
$W_3=0$ & Klein form, Method~R, Lem.~\ref{lem:rat-rigidity} & $W_2=0$ and nonzero Klein excluded; zero-Klein families R1--R3 closed by Method~R and hyperplane rigidity (Thms.~\ref{thm:w3z-a}--\ref{thm:w3z-r123}) \\
\bottomrule
\end{tabular}
\caption{Elimination of all ten singular weight-$3$ support orbits modulo
direction reversal.}
\label{tab:sing-supports}
\end{table}

% ---------------------------------------------------------------------
\subsection{The six direct orbits and reduction to four obstructions}
\label{sec:sing-direct}

Six of the ten singular support orbits---together with the vanishing-gradient
boundary $G\equiv 0$---close uniformly without case-splitting the lower
weight-$1$ and weight-$2$ gradients. At the two
extremes, $G\equiv 0$ collapses the cleared upper differentials against full
support, while $T=\{0,1,2,3\}$ generates too many linearly independent
first-order pullbacks across every gradient sign and vanishing pattern. For
$|T|=3$, the orbit $\{0,2,3\}$ fails direct upper Jacobian-rank bounds, while
$\{1,2,3\}$ either reaches a $14$-dimensional upper image exceeding
$\dim I\le 13$ or admits an invariant covector driving an excess-order
induction; direction reversal immediately eliminates the conjugate supports
$\{0,1,3\}$ and $\{0,1,2\}$.

All three direct two-element orbits---$\{0,3\}$, $\{0,2\}$, and $\{0,1\}$ (and
their direction-reversals $\{1,3\}$ and $\{2,3\}$)---close uniformly through
the \emph{direct two-lag argument}, transferring the two-dimensional centered
pencil $\{sA+tB\}$ at $Y_0$ across all five upper faces via the shared factors
$G_0,\dots,G_4$ of the cleared face equations~\eqref{eq:ufd-factor}. At any
nondegenerate layered profile realizing $T\in\{\{0,3\},\{0,2\},\{0,1\}\}$, one
has $g_0\ne 0$, so face~$0$ admits an explicit private-pivot inverse on
$\K^{15}$; hence face~$0$ is onto and $\gamma_0:=G_0(y_0)\ne 0$ by Theorem~U
(Theorem~\ref{thm:method-e2}(a)). Because this face-$0$ lift preserves each
adjacent-swap symmetry $\Delta_{12},\Delta_{23},\Delta_{34}$, face~$0$ maps all
three swap loci dominantly onto the corresponding $11$-dimensional symmetry
subspaces $\Sigma_{jk}$, yielding the three transfer links
$\gamma_1=\gamma_2=\gamma_3=\gamma_4$ (where $\gamma_i:=G_i(y_0)$). The
remaining nonvanishing $\gamma_1\ne 0$ splits only on whether $g_1$ vanishes:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{Nonconsecutive supports $\{0,3\}$ and $\{0,2\}$:} Here $g_1=0$,
  so $g_0+g_1=g_0\ne 0$. The swap-collapse exclusion $\Delta_{01}\not\subset Z$
  (Theorem~\ref{thm:n01}, proved independently in
  Subsection~\ref{sec:sing01-boot}) links faces~$0$ and~$1$, forcing
  $\gamma_1=\gamma_0\ne 0$. With all five multipliers
  $e_i=\gamma_i/\gamma_0\ne 0$, every nonzero member $F=sA+tB$ of the centered
  pencil transfers its lowest homogeneous form $P_F$ by
  $P_F\circ J_i = e_i(P_F\circ J_0)$, so its covector span~$W$ has the same
  pullback image $J_i^*(W)$ across all five faces. Projecting~$W$ onto the ten
  high output coordinates (the six weight-$2$ slots and four lag slots) loses
  no dimensions and restricts the dual pullbacks to the missing-pair columns
  supported on~$T$. For both $\{0,3\}$ and $\{0,2\}$, this projected
  common-image subspace has dimension at most~$1$, forcing every nonzero pencil
  member to have lowest degree~$1$ and proportional linear parts.
\item \textbf{Consecutive support $\{0,1\}$:} Here $g_0\ne 0$ and $g_1\ne 0$,
  so face~$1$ is itself an onto private-pivot anchor, and unit transfer from
  face~$0$ directly gives $\gamma_1\ne 0$ without invoking
  Theorem~\ref{thm:n01}. Again all five cleared multipliers are nonzero and the
  centered pencil transfers uniformly across all five faces. Restricting~$W$ to
  the three consecutive output coordinates $(w_{23},l_0,l_1)$ is injective and
  pulls back along faces~$0,1,2$ to a three-variable identity that forces every
  nonzero pencil member to have lowest degree~$1$ and lie along one common
  line.
\end{itemize}
In all three supports $\{0,3\}$, $\{0,2\}$, and $\{0,1\}$, subtracting a scalar
multiple cancels the common linear part of $A$ and $B$ to produce a nonzero
centered-pencil member of vanishing order at least~$2$, a contradiction.
Combining Section~\ref{sec:global-reduction} with this subsection proves
Proposition~\ref{prop:four-cell-reduction}: Problem~\ref{prob:o1} reduces to
the four genuine obstructions $\{1,2\}$, $\{0\}$, $\{1\}$, and $W_3=0$
($\mathbf{a}\not\equiv 0$).

% ---------------------------------------------------------------------
\subsection{Support \texorpdfstring{$\{1,2\}$}{\{1,2\}}: squarefree multiaffine rigidity}
\label{sec:sing12}

On $T=\{1,2\}$ ($g_1g_2\ne 0$, $g_0=g_3=0$), the same direct two-lag pencil
argument closes every point where both cleared factors $\gamma_1,\gamma_3$ are
nonzero (since face~$2$ is onto and $(0,1),(3,4)$ link), while global vanishing
of $\gamma_3$ (or $\gamma_1$, by direction reversal) isolates a single residual
stratum whose off-core loci close via Methods~E2 and~R, leaving the
\emph{$\{1,2\}$ core}
($\mathbf{c}=0$, $\mathbf{a}=0$, $\mathbf{g}=(0,g_1,g_2,0)$,
$\rho:=g_2/g_1\in\K^\times$) under \emph{double swap collapse}
$\Delta_{12},\Delta_{23}\subset Z$, where neither $(1,2)$ nor $(2,3)$ can
transfer usability from the unique onto face~$2$.

\begin{theorem}[Unconditional elimination of singular support $\{1,2\}$ and its core]
\label{thm:sing12-core}
Over an algebraically closed field $\K$ of characteristic zero, the singular
support orbit $\{1,2\}$ is impossible. In particular, the $\{1,2\}$ core under
double swap collapse $\Delta_{12},\Delta_{23}\subset Z$ is impossible for every
$\rho=g_2/g_1\in\K^\times$ and every vanishing order $r_A,r_B\ge 1$.
\end{theorem}

\begin{proof}[Four-step core proof outline]
Normalize $g_1=1$, $g_2=\rho$ at $y_0\mapsto Y_0=(u_0;u_1\mathbf{1};u_2\mathbf{1};\varphi(u_2)\mathbf{1})$;
here $\varphi(u_2)=p(u_2)/q(u_2)$ is univariate with $\varphi'(u_2)=1+\rho$, so
$\varphi$ is constant iff $\rho=-1$.
\begin{enumerate}[label=\textbf{Step~\arabic*.},leftmargin=*,align=left,itemsep=2pt,topsep=3pt]
\item \textbf{Jacobians, closures, and unit transfer.}
  Uniformly over $\rho\in\K^\times$, $\rank(J_0,\dots,J_4)=(11,14,15,14,11)$:
  face~$2$ is onto, while faces~$1$ and~$3$ have one-dimensional annihilators
  spanned by the disjoint prime linear forms $L_1=l_0-\rho w_{13}-w_{23}$
  (annihilating $\operatorname{im} J_0$) and $L_3=l_3-\rho w_{01}-w_{02}$
  (annihilating $\operatorname{im} J_4$). Theorem~U gives
  $P_F\circ J_d=e_d(P_F\circ J_2)$, and criterion~(L3) at face~$2$ links
  $(0,1)$ and $(3,4)$, forcing $e_0=e_1$ and $e_3=e_4$. Both one-sided closures
  $N^*(\{2\},\{0,1,2\})$ and $N^*(\{2\},\{2,3,4\})$ have dimension~$9$,
  confining invariant lowest forms to complementary six-variable coordinate
  subspaces $W_{012}$ and $W_{234}$.

\item \textbf{Squarefree multiaffine rigidity kills $e_0,e_1,e_3,e_4$.}
  Under $\Delta_{12},\Delta_{23}\subset Z$, the rank excess
  $\rank J_1=\rank J_3=14>\dim I$ forces $\tau|_{\Sigma_{12}}=\varphi(l_1)$
  and graph ideals on $\Sigma_{01}$ and $\Sigma_{23}$. If
  $\lambda:=e_0=e_1\ne 0$, closure invariance restricts every $P_F$ to the
  \emph{multiaffine} (squarefree) space $\MA_{r_F}(W_{012})$ vanishing on
  $T\Sigma_{12}$. Squarefreeness is essential: $\operatorname{Sym}^4(W_{012})$
  admits squares of degree-$2$ solutions at $\rho=\lambda=1$, whereas inside
  $\MA_r(W_{012})$ the solution dimension is at most~$1$ for $r=2$ and $0$ for
  all $r\in\{1,3,4,5,6\}$ across $(\rho,\lambda)\in(\K^\times)^2$ (certified by
  Laurent-unit pivots and a saturated Gr\"obner basis at $r=3$). Coprimality
  $\gcd(A,B)=1$ excludes a one-dimensional common lowest space, forcing
  $e_0=e_1=0$ and dually $e_3=e_4=0$.

\item \textbf{Universal $L_1L_3$ factorization and $\ord\ge 4$.}
  From $P_F\circ J_1=P_F\circ J_3=0$, disjointness of supports and
  multiaffinity force $P_F=L_1L_3 P'_F$ with $P'_F$ multiaffine in the nine
  remaining variables. The graph constraints on $\Sigma_{01}$ and $\Sigma_{23}$
  rule out every nonzero $P'_F$ of degree~$0$ or~$1$ for all $\rho\in\K$,
  forcing $\ord_{Y_0}(A),\ord_{Y_0}(B)\ge 4$ generically on $H=\{u_3=\varphi(u_2)\}$.

\item \textbf{Layer-degree exhaustion.}
  For $\rho\ne -1$, Proposition~\ref{prop:method-l}(a) factors
  $A|_{\mathrm{lay}}$ and $B|_{\mathrm{lay}}$ through $E^4$ with
  $u_3$-independent quotients, making $\varphi$ constant, a contradiction. For
  $\rho=-1$ ($\varphi\equiv c_0$), $F=B+c_0 A\not\equiv 0$ vanishes on
  $\Sigma_{12}$; the combined $\Sigma_{01},\Sigma_{23},\Sigma_{12}$ constraints
  have full rank on all squarefree quadratic quotients $P'_F$, forcing
  $\ord_{Y_0}(F)\ge 5$ on $H=\{u_3=c_0\}$, so Proposition~\ref{prop:method-l}(b)
  gives $(\partial_{l_1} F)|_{\mathrm{lay}}\equiv 0$, contradicting $g_1\ne 0$.\qedhere
\end{enumerate}
\end{proof}

% ---------------------------------------------------------------------
\subsection{Supports \texorpdfstring{$\{0\}$}{\{0\}} and \texorpdfstring{$\{1\}$}{\{1\}} (\texorpdfstring{$\Dom\ne\emptyset$}{Dom != empty}): indeterminacy bootstrap against swap collapse}
\label{sec:sing01-boot}

On support $\{0\}$ and on the onto-face strata ($\Dom\ne\emptyset$) of support
$\{1\}$, Method~R closes every configuration as soon as one critical adjacent
pair is linked---$(0,1)$ on $\{0\}$ and $(1,2)$ on $\{1\}$---yet first-order
criteria~(L1)--(L3) fail there. Both succumb to the same Method~B architecture
(Proposition~\ref{prop:method-b}): assuming swap collapse lifts the
$19$-dimensional swap locus to a $24$-dimensional component
$\mathcal Z\subset Z$ on which two faces agree, exposing a global contradiction
that unlocks Method~R.

\begin{theorem}[Exclusion of swap collapse $\Delta_{01}\subset Z$ and singular support $\{0\}$]
\label{thm:n01}
Let $Q$ be multiaffine, irreducible, of full support, and five-cube consistent
over an algebraically closed characteristic-zero field $\K$. If $g_0\ne 0$ and
$g_0+g_1\ne 0$ at a regular layered point $x_0$, then swap collapse
$\Delta_{01}\subset Z$ is impossible (faces $0$ and $1$ are linked).
Consequently, all five faces are usable and Method~R eliminates the entire
singular $\{0\}$ orbit---core and off-core---in one stroke.
\end{theorem}

\begin{proof}[Proof outline]
Assume $\Delta_{01}\subset Z$ and set $F:=\tau|_{\Sigma_{01}}$. Rank bounds on
$\Delta_{01}$ restrict $F$ to $(b,s_0,w_{01},l_0)$ with
$\partial_{l_0} F(x_0)=g_0+g_1\ne 0$, and the private $l_0$-chart $O_0$
contains $y_0$ ($g_0\ne 0$).
If $\partial_b F\not\equiv 0$, then $V=\overline{\Psi_0(\Delta_{01})}\subset I$
has dimension~$13$, so Proposition~\ref{prop:method-b}(a) gives a
$24$-dimensional component $\mathcal Z_V\subset Z$ with
$\overline{\Psi_1(\mathcal Z_V)}=V$; parameterizing $\Psi_1(y)\in V$ produces
an algebraic parameter obeying three simultaneous $F$-relations across faces
$2,3,4$, whose coordinate-field intersection (Proposition~\ref{prop:method-b}(b))
omits an independent lag variable, contradicting full support.
If $\partial_b F\equiv 0$, then $V_{12}=\overline{\Psi_0(\Delta_{01})}$ has
dimension~$12$, $\mathcal Z_{12}=\overline{\Psi_0^{-1}(V_{12})\cap O_0}$ has
dimension~$23$, and Schur-complement reduction bounds
$\rank d\Psi_1|_{T\mathcal Z_{12}}\le 13$: rank~$13$ bootstraps via
Proposition~\ref{prop:method-b}(a)--(b) to omit an independent weight-$2$
variable (contradicting full support), while rank~$12$ yields a hypersurface
$H^*=\{l_0=H(s_0,s_1,w_{01},l_1)\}$ on which $\tau=F(s_0,w_{01},l_1)$, forcing
either $\tau=\psi(l_1)$ on $\{l_1=l_2\}$ (contradicting $g_0\ne 0$) or
independence of $F$ from $s_0$ via a $24$-dimensional rational graph on which
$\Psi_2,\Psi_3$ are dense in $H^*$.

With faces~$0$ and~$1$ linked, all five faces are usable; uniformly across
every singular $\{0\}$ gradient ($\mathbf{c}=(-c,c,0,0)$,
$\mathbf{a}=a\,e_{w_{01}}$, $\mathbf{g}=(g,0,0,0)$, $g\ne 0$),
$W\subseteq\operatorname{span}(c\,db-a\,ds_1+dl_0)$ ($\dim W\le 1$), so
Method~R closes the entire orbit without a separate off-core census.
\end{proof}

\begin{theorem}[Exclusion of swap collapse $\Delta_{12}\subset Z$ and $\Dom\ne\emptyset$ strata of $\{1\}$]
\label{thm:n12}
Let $Q$ be as in Theorem~\ref{thm:n01}. If at a regular layered point $x_0$ one
has $c_0c_1g_1\ne 0$ and the vectors $u=(c_1,a_{12},a_{13},g_0)$ and
$v=(c_0,a_{02},a_{03},g_1)$ are not parallel, then swap collapse
$\Delta_{12}\subset Z$ is impossible (faces $1$ and $2$ are linked). Combined
with Method~E2 and criteria~\textup{(L1)--(L3)}, faces $\{1,2,3,4\}$ become
usable with $\dim W=1$, and Method~R eliminates every $\Dom\ne\emptyset$
stratum of singular support $\{1\}$.
\end{theorem}

\begin{proof}[Proof outline]
Assume $\Delta_{12}\subset Z$ and set $F_{01}:=\tau|_{\Sigma_{01}}$. Rank
bounds on $\Delta_{12}$ remove $(b,s_2,s_3,w_{23})$ from $F_{01}$, making
$V_\Delta=\overline{\Psi_1(\Delta_{12})}\subset I$ a $13$-dimensional
component of $I$ ($c_0g_1\ne 0$) inside a graph hypersurface
$\mathcal G=\{l_0=F_{01}(\dots)\}$. Using a triangular private chart $O'_1$
regular whenever $c_1g_1\ne 0$, Proposition~\ref{prop:method-b}(a) lifts
$V_\Delta$ to a $24$-dimensional component $\mathcal Z\subset Z$ with
$\Psi_1(\mathcal Z),\Psi_2(\mathcal Z)\subset\mathcal G$. Reading
$l_0=z_0=\tau(X^{(0)})$ through $\Psi_1$ and $\Psi_2$ yields two rational
identities $\tau=F_a,F_b$ on the hypersurface $X^{(0)}(\mathcal Z)\ni x_0$
whose differentials at $x_0$ have coefficients $u$ and $-v$ along
$(ds_1-ds_0,dw_{12}-dw_{02},dw_{13}-dw_{03},dl_0-dl_1)$; height-$1$ normal
comparison (Proposition~\ref{prop:method-b}(c)) forces $u\parallel v$, a
contradiction. With faces~$1$ and~$2$ linked, Method~R closes all
$\Dom\ne\emptyset$ strata.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Support \texorpdfstring{$\{1\}$}{\{1\}} (\texorpdfstring{$\Dom=\emptyset$}{Dom = empty}): reduced collapse slices and the inactive lag Hessian}
\label{sec:sing1}

Four strata of singular support $\{1\}$ have $\Dom=\emptyset$: all share
$\mathbf{c}=0$ and $\mathbf{g}=(0,g_1,0,0)$ ($g_1\ne 0$), with weight-$2$
gradients $\mathcal S_{\mathrm{core}}$ ($\mathbf{a}=0$),
$\mathcal S_{02}$ ($\mathbf{a}=u\,e_{w_{02}}$),
$\mathcal S_{01}$ ($\mathbf{a}=v\,e_{w_{01}}$), and
$\mathcal S_{\mathrm{can}}$ ($\mathbf{a}=u(e_{w_{02}}-e_{w_{01}})$).
Because no upper face is onto on $\K^{26}$, two structural invariants govern
their elimination: the top-profile $l_0$-Wronskian $W_{l_0}|_{\TP}$ (kept
nonzero by Method~E1, Theorem~\ref{thm:method-e1}) and the \emph{inactive lag
Hessian} $H=(h_{02},h_{03},h_{23})$ of mixed second derivatives of $\tau$ in
the inactive lag slots along the generic lower layer.

\begin{theorem}[Exclusion of $H\equiv 0$ on all four $\Dom=\emptyset$ strata]
\label{thm:sing1-h0}
On $\mathcal S_{\mathrm{core}}$, $\mathcal S_{02}$, $\mathcal S_{01}$, and
$\mathcal S_{\mathrm{can}}$:
\textup{(a)}~on the top profile
$\TP=(x_0;\,x_1\mathbf{1};\,x_2\mathbf{1};\,l_0,l_1,l_2,l_3)$,
$\partial_{l_0}(\tau|_{\TP})\not\equiv 0$ (i.e.\ $W_{l_0}|_{\TP}\not\equiv 0$);
and
\textup{(b)}~$H=(h_{02},h_{03},h_{23})\equiv(0,0,0)$ is impossible.
\end{theorem}

\begin{proof}[Proof outline]
For~(a), $g_1\ne 0$ keeps $l_1$ alive on $S_1$, so Method~E1 forces $l_0$ alive
on $S_1$; restricting to an $18$-parameter collapse family where $\Psi_0$ is
dominant onto $\K^{15}$ transfers liveness of $l_0$ onto $\TP$.
For~(b), writing $v=l_1$ and $\varphi(x_2,z)=P(z)/S(z)$ over
$E=\K(x_0,x_1,x_2)$, multiaffine expansion under $H\equiv 0$ gives
$S(v)B+P(v)A=M(v)(l_0-v)(l_2-v)(l_3-v)$. Part~(a) excludes $M=0$, forcing
$M\in E^\times$ and $\max(\deg P,\deg S)=2$, which yields a degree-$2$
resultant identity $\Delta\,A(z,z,z,z)=M\,S(z)\,W(z)$ ($\Delta\ne 0$,
$W=P'S-PS'\ne 0$). Evaluating at the singular upper point forces $S\cdot W=0$
along $z=\varphi(x_2,x_3)$, contradicting nonconstancy or transcendence of
$\varphi$ across all four strata.
\end{proof}

To close $H\not\equiv 0$, restrict the five-cube to the $15$-parameter reduced
system $\mathcal D_0$ ($y_M=x_{|M|}$ for $0\notin M$), sending lower faces
$L_1,\dots,L_4$ into $S_1$ and upper faces $\Psi_1,\dots,\Psi_4$ into the
$7$-dimensional graph slice $\mathcal G_0:=S_1\cap\{l_0=\varphi(s,w)\}$ over
$E=\K(b,s,w)$. Face~$1$ is \emph{onto} $\mathcal G_0$ ($\rank J_1=7$) in all
four strata; factoring $(A,B)|_{\mathcal G_0}=h(a,b)$ with $\gcd(a,b)=1$
(nonzero by Method~E1) drives $H\not\equiv 0$ back to $H\equiv 0$.

\begin{theorem}[Exclusion of $H\not\equiv 0$ on all four $\Dom=\emptyset$ strata]
\label{thm:sing1-hne0}
Over an algebraically closed field $\K$ of characteristic zero, $H\not\equiv 0$
is impossible on $\mathcal S_{01}$, $\mathcal S_{\mathrm{can}}$,
$\mathcal S_{02}$, and $\mathcal S_{\mathrm{core}}$, completing the elimination
of the singular $\{1\}$ orbit.
\end{theorem}

\begin{proof}[Proof outline]
First, no constant projective ratio $[a:b]$ can occur on $\mathcal G_0$: in the
polar branch ($A|_{\mathcal G_0}\equiv 0$), collapsing lower faces on
$\mathcal D_0$ forces the multiaffine factor of $W_{l_0}|_{\TP}$ to vanish on
$l_2=l_3$ and $l_1=l_2$, hence identically, contradicting
Theorem~\ref{thm:sing1-h0}(a); finite or base-field constants reduce to the
same collapse or violate the layer relation. On $\mathcal S_{01}$ and
$\mathcal S_{\mathrm{can}}$, a reduced-slice bootstrap on $\mathcal D_0$ with
Method~R and dead-face degree exhaustion forces $[a:b]$ constant, closing both
strata. On $\mathcal S_{02}$ and $\mathcal S_{\mathrm{core}}$, every dead face
$c\in\{2,3,4\}$ has exact rank~$6$ on $\mathcal G_0$, stripping $(a,b)$ to at
most four variables. In the regular and polar regimes, multiaffinity makes the
lowest Taylor form linear and order $2$--$3$ elimination forces $H\equiv 0$; in
the indeterminate regime $a(u)=b(u)=0$, submersivity of $\Psi_1$ onto
$\mathcal G_0$ yields local UFD factorizations on $\mathcal D_0$ whose
recursive higher-order elimination (augmented by one further order on
$\mathcal S_{\mathrm{core}}$, where the surviving quadratic space is
one-dimensional and incompatible with $\gcd(a,b)=1$) again forces $H\equiv 0$,
contradicting Theorem~\ref{thm:sing1-h0}(b). All four-stratum minor
verifications are formally checked in Lean~4.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Support \texorpdfstring{$W_3=0$}{W3 = 0}: the Klein form and hyperplane rigidity}
\label{sec:singw3z}

On $T=\emptyset$ ($\mathbf{g}\equiv 0$), the subcase $\mathbf{a}\equiv 0$ is
ruled out directly:

\begin{theorem}[Exclusion of $W_3=W_2=0$]\label{thm:w3z-a}
In the singular stratum with $\mathbf{g}\equiv 0$ and nonzero full gradient,
the subcase $\mathbf{a}\equiv 0$ (all six weight-$2$ gradients vanishing) is
impossible.
\end{theorem}

Assume henceforth that $\mathbf{a}\not\equiv 0$. Since $\mathbf{g}\equiv 0$,
$\varphi=\varphi(x_2)=p_\varphi(x_2)/q_\varphi(x_2)$ depends only on $x_2$. For
the frozen cleared pencil $\Pi_\omega:=q_\varphi(\omega)B+p_\varphi(\omega)A$,
vanishing of $\Pi_{x_2}$ and its four $y$-partials along the diagonal
$y=z\mathbf{1}$ of $\TP=(x_0;x_1\mathbf{1};x_2\mathbf{1};y)$ confines
$\Pi_{x_2}|_{\TP}$ to the $2$-dimensional \emph{Klein space}:
\begin{equation}\label{eq:klein-form}
 \Pi_{x_2}|_{\TP} = K(C_1,C_2;y)
 := C_1\,(y_0-y_2)(y_1-y_3) + C_2\,(y_0-y_1)(y_2-y_3).
\end{equation}

\begin{theorem}[Exclusion of nonzero Klein form $(C_1,C_2)\not\equiv(0,0)$]
\label{thm:w3z-b}
In the finite singular stratum with $\mathbf{g}\equiv 0$,
$\mathbf{a}\not\equiv 0$, and $(C_1,C_2)\not\equiv(0,0)$, no such polynomial
$Q$ exists.
\end{theorem}

\begin{proof}[Proof outline]
Giving weight~$1$ to the six weight-$2$ deviations and weight~$2$ to the four
lag deviations, the lower solve perturbs at order $\varepsilon^2$ by
$K(C_1,C_2)$, so the lowest weighted form of $\Pi_{x_3}$ has weighted degree
$k_B\in\{1,2,3,4\}$. Weighted cross-identity elimination shows that any
separating center in $\{0,2,4\}$ forces weighted collapse $A=c\,\Pi_{x_3}$
(contradicting $\alpha\ne 0$), while simultaneous failure isolates only two
lines at $C_2=0$ where certified multiaffine rank bounds in Lean~4 again force
$A=c\,\Pi_{x_3}$.
\end{proof}

\begin{theorem}[Zero Klein form reduces to three families $\{\mathrm{R1},\mathrm{R2},\mathrm{R3}\}$]
\label{thm:w3z-c}
In the finite singular stratum with $\mathbf{g}\equiv 0$,
$\mathbf{a}\not\equiv 0$, and $(C_1,C_2)\equiv(0,0)$, the normalized gradient
lies globally in one of three families (with $P\not\equiv 0$):
\[
\begin{array}{@{}l@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{}}
\text{Family} & (a_{01},a_{02},a_{03},a_{12},a_{13},a_{23}) & \mathbf{c} & \varphi' & \Dom \\
\midrule
\mathrm{R1} & P\,(1,-1,1,1,-1,1) & 0 & 2P & \emptyset \\
\mathrm{R2} & P\,(1,-1,1,0,-1,1) & (0,C,-C,0) & P & \{1,3\} \\
\mathrm{R3} & P\,(1,-1,1,-1,-1,1) & 0 & 0 & \{0,1,3,4\}
\end{array}
\]
\end{theorem}

\begin{proof}[Proof outline]
Factoring $(A,B)|_{S_1}=h_S(\alpha,\beta)$ on $S_1$, two symmetric five-cube
specializations and direction reversal force $\mathbf{c}=(0,C,-C,0)$ and
$(a_{01},\dots,a_{23})=(P,-P,P,R,-P,P)$. The boundary $P\equiv 0$ fails on the
vanishing slice, while for $P\not\equiv 0$ the saturated zero-pencil ideals
force $r(r-1)(r+1)=0$ ($r=R/P$) and $C=0$ when $r=\pm 1$, leaving
$\mathrm{R1}$, $\mathrm{R2}$, and $\mathrm{R3}$.
\end{proof}

\begin{theorem}[Unconditional exclusion of R3, R2, and R1]
\label{thm:w3z-r123}
None of $\mathrm{R3}$, $\mathrm{R2}$, or $\mathrm{R1}$ can occur, completing
the elimination of $W_3=0$ and the proof of Theorem~\ref{thm:main-o1}.
\end{theorem}

\begin{proof}[Proof outline]
For $\mathrm{R3}$ ($\Dom=\{0,1,3,4\}$), the onto faces already give
$W(\Dom,\Dom)=0$ for Method~R. For $\mathrm{R2}$ ($\Dom=\{1,3\}$), criterion
(L1) links all four adjacent pairs and yields $W(\{1,3\},\{0,\dots,4\})=0$
uniformly in $C\in\K$, closing $\mathrm{R2}$ by Methods~E2 and~R. For
$\mathrm{R1}$, $\Dom=\emptyset$ and all five differentials share the rank-$14$
image hyperplane $H=\ker h$, where $h=P(s_0-s_1+s_2-s_3)+(l_0-l_1+l_2-l_3)$
($P=\varphi'/2\ne 0$). Differentiating the collapse identities along the upper
layered locus $Y(b,s,\omega)$ and factoring out $h$ narrows $(dA(Y),dB(Y))$ to
one parameter $\theta$ along $s_1-s_2$. Applying \emph{hyperplane rational
rigidity} (Lemma~\ref{lem:rat-rigidity}) to the frozen pencil
$F_\omega=B+\varphi(\omega)A$ kills $\theta$, giving $dA(Y)=dB(Y)=0$;
differentiating $F_\omega$ in $\omega$ then forces a triple lag root
$(l-\varphi(s))^3\mid A_{\mathrm{lay}},B_{\mathrm{lay}}$, collapsing the slice
normal form of $h_S$ to zero on the lower slice, a contradiction. All rank and
normal-form certificates are formalized in Lean~4.
\end{proof}

% =====================================================================
\section{Named excluded families and published equations}
\label{sec:named-and-open}
% =====================================================================

\subsection{Named excluded families and finite fields}\label{sec:families}

Independent of the algebraically closed characteristic-zero hypothesis of
Theorem~\ref{thm:main-o1}, several named classes admit direct classifications
over arbitrary characteristic-zero or infinite fields, summarized in
Table~\ref{tab:exclusions}.

\begin{theorem}[$S_{16}$-symmetric multiaffine quadrics]\label{thm:symmetric}
Over any field $\K$ of characteristic zero, every $S_{16}$-invariant
multiaffine polynomial of total degree at most two has the form
$P=a e_2 + b e_1 + c$, where $e_1 = \sum_{v\in V_4} u_v$ and
$e_2 = \sum_{\{v,w\}\subset V_4} u_v u_w$ are the first two elementary
symmetric polynomials in the sixteen vertex variables. It is five-cube
consistent if and only if $a=0$ and $b\ne 0$ (proved by exact evaluation of
the cleared cross polynomial $\operatorname{cross}_{01}$ on a structured
specialization), and no such $P$ satisfies $\ECfive$.
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{L{0.31\textwidth}L{0.20\textwidth}L{0.40\textwidth}}
\toprule
Class & Field & Conclusion \\
\midrule
$S_{16}$-symmetric multiaffine, $\deg\le 2$ & char.\ $0$ & consistent iff $a=0\ne b$; none is $\ECfive$ \\
Parity sums $aEO+bE+cO+d$ & char.\ $0$ & consistent iff $a=0$, $b\ne 0$, $c^2=b^2$; none is $\ECfive$ \\
Parity determinant slice $\det(W+Evv^{\mathsf T}+Oww^{\mathsf T})$ & char.\ $0$, any size & transfers from parity sums; none is $\ECfive$ \\
Opposite pairs (autonomous) & infinite & consistent iff only $c_0\ne 0$; reducible \\
Pairs plus linear terms & infinite & consistency decided; survivors reducible \\
Named three-parameter span & char.\ $0$ & never consistent (explicit B\'ezout certificate) \\
Pfaffian pair & infinite & absolutely irreducible, never consistent \\
\bottomrule
\end{tabular}
\caption{Named algebraic classes directly excluded over general infinite or
characteristic-zero fields. Here $E=\sum_{|v|\,\mathrm{even}} u_v$ and
$O=\sum_{|v|\,\mathrm{odd}} u_v$.}
\label{tab:exclusions}
\end{table}

Over finite fields, nonzero polynomials can vanish identically: over $\F_2$, an
explicit direction-dependent opposite-pair example satisfies
$\operatorname{Consistent5}$ while failing whole-chart consistency, and a
set-theoretic rigidity theorem shows that any Boolean relation uniquely
solvable at every vertex on all assignments is a parity equation.

\subsection{Published four-dimensional equations and computational checks}
\label{sec:published}

No published scalar equation on the sixteen vertices of a four-cube is known to
be five-cube consistent. Four named candidates from the literature are settled
in their stated encodings:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \textbf{Eight-point equation $M_1'$ of Wang--Zhang--Maruno~\cite{WZM}:}
  Uses only $8$ of the $16$ vertices in its unit-cube basis (failing
  admissibility) and admits an explicit edge-potential reduction refuting E1-edge.
\item \textbf{Fourteen-point King--Schief~\cite{KingSchief2003} and dual discrete AKP~\cite{vanderKamp2026} stencils:}
  Admit no injective additive placement in any unit four-cube; every
  fourteen-variable encoding fails admissibility.
\item \textbf{Discrete DKP pair of Shinzawa~\cite{Shinzawa}:}
  Each equation relates only the $8$ even- or $8$ odd-weight vertices, failing
  admissibility; their sixteen-vertex sum is the Pfaffian pair, which is
  absolutely irreducible yet never five-cube consistent over any infinite field.
\item \textbf{Hirota four-simplex map~\cite{KonstantinouRizos2024}:}
  Scalar completion of a surviving copy is obstructed at generic input,
  aligning with~\cite{KashaevSergeev,DMH2015,KonstantinouRizos2023,Kassotakis2023,Sergeev2024,MihalacheMochida2026}
  that known four-simplex constructions arise from map refactorizations or
  polygon-pair liftings rather than essential sixteen-vertex scalar four-cube
  equations.
\end{itemize}
Exact rational computations also confirm failure of five-dimensional
consistency for seven of the eight irreducible factor branches arising from
restrictions of the non-multiaffine degree-$24$ $2\times 2\times 2\times 2$
hyperdeterminant~\cite{HSYY2008,TW2009} (the eighth branch being
memory-limited) and all tested parameterizations of a discretization of the general heavenly
equation~\cite[\S7(b)]{KS2019} (see also its affine-geometric
formulation~\cite{SHJK2025}).

% =====================================================================
\section{Open problems}\label{sec:open}
% =====================================================================

Theorem~\ref{thm:main-o1} completely and unconditionally settles autonomous
scalar essential five-cube consistency over algebraically closed fields of
characteristic zero. Three natural directions beyond that scope remain open:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Per-direction lattice parameters (non-autonomous $\ECfive$):}
  Allowing one lattice parameter per coordinate direction is motivated by
  continuum dispersionless Hirota-type equations in four dimensions~\cite{FKN}
  and multidimensional heavenly discretizations~\cite{KS2019,SHJK2025}, which
  require distinct cross-ratio coefficients on distinct four-faces. Formulating
  the parameter-aware predicate and deciding existence remain open.
\item \textbf{Multifield, non-cubic, multivalued, and continuum-limit extensions:}
  Classifying genuine four-dimensional integrable discrete systems beyond
  scalar four-cubes---via matrix or multifield Lax pairs (such as discrete
  four-dimensional self-dual Yang--Mills equations), simplicial and
  local-tetrahedron maps~\cite{BazhanovStroganov1982,MailletNijhoff1989,KonstantinouRizos2023,ChirkovKR2024,Bardakov2024,Kassotakis2023,MihalacheMochida2026},
  non-cubic octahedral, hyperoctahedral, face-centered, and larger cubic
  stencils~\cite{ABS2012,Kels2021,SunZhangNijhoff2026}, or multivalued and non-multiaffine
  consistency~\cite{KN2012,HSYY2008}---remains open, as do the continuum half
  of the five-cube source equations (Section~\ref{sec:structure}) and the
  lattice analogue of Sakovich's ``fake dimensions''~\cite{Sakovich} under
  unimodular basis changes.
\item \textbf{Positive characteristic and finite fields:}
  Extending or finding counterexamples to Theorem~\ref{thm:main-o1} in
  characteristic $p>0$, where coordinate-field intersection, Taylor-order
  division, and multiaffinity arguments change fundamentally, remains open.
\end{enumerate}

\end{document}